\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,microtype}
\usepackage{tikz-cd,booktabs}
\usetikzlibrary{arrows.meta}
\tikzcdset{arrow style=tikz,diagrams={>={Stealth[length=3.3pt,width=3.6pt]}}}
\makeatletter
\renewcommand{\@settitle}{\begingroup\centering
  \normalfont\fontsize{18}{22}\selectfont\@title\par\endgroup}
\makeatother
\usepackage[textwidth=6.10in,textheight=8.70in,centering,headheight=13pt,headsep=19pt]{geometry}
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{bookmarksdepth=2,pdftitle={Geometric monodromy of primitive rational curves on K3 surfaces},pdfsubject={The enumerative cover in a primitive polarization},pdfkeywords={K3 surface, rational curve, geometric monodromy, Calogero--Moser space}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\PP}{\mathbb P}\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}\newcommand{\ZZ}{\mathbb Z}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\cO}{\mathcal O}\newcommand{\Sym}{\mathfrak S}\newcommand{\Alt}{\mathfrak A}
\numberwithin{equation}{section}
\title[Monodromy of primitive rational curves]{Geometric monodromy of primitive rational curves\\ on K3 surfaces}
\author{Aarush Sheth}
\date{}
\begin{document}
\begin{abstract}
Let \(N_g\) be the number of rational curves in the primitive polarization class on a general complex K3 surface of genus \(g\).
We prove that the geometric monodromy group of these curves is the full symmetric group \(\Sym_{N_g}\) for every \(g\ge2\). The proof uses an elliptic degeneration in which each curve is indexed by a choice of partition at each of the twenty-four nodal fibers. To see how these labels change under monodromy, we let two fibers coalesce while keeping the other partitions fixed. After rescaling near the collision, the rational curves on the resulting pencil correspond to the stationary points of a cubic Hamiltonian on Calogero–Moser space. Following these curves through deformations of the pencil gives permutations that generate a subgroup containing the alternating group. To finish, we obtain an odd permutation by constructing a real cuspidal degeneration across which the number of real rational curves changes by two modulo four.

\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let \(H\) be a primitive ample line bundle of square \(2g-2\) on a complex K3 surface \(X\), with \(g\ge2\).
On a general such surface the rational curves in \(|H|\) are integral, each with \(g\) ordinary nodes \cite{chen}.
Their number \(N_g\) is the coefficient
\begin{equation}\label{eq:count}
             N_g=[q^g]\prod_{n\ge1}(1-q^n)^{-24}
\end{equation}
predicted by Yau and Zaslow \cite{yz}.
Beauville related this count to the Euler characteristics of compactified Jacobians \cite{beauville}.
Bryan and Leung recovered it by following the curves to an elliptic K3 surface \cite{bl}.
We shall use the same specialization to study how the curves are permuted as \((X,H)\) varies.

Write \(\mathcal F_g\) for the moduli stack of primitively polarized K3 surfaces of genus \(g\).
Over a connected dense open \(U_g\subset\mathcal F_g\) the rational members of the polarization form a finite étale cover \(\rho:\mathcal R_g\to U_g\).
At \(u\in U_g(\CC)\) let \(G_g\) be the image of the fundamental group of \(U_g\) on the fiber \(\mathcal R_{g,u}\).

\begin{theorem}\label{main}
For every \(g\ge2\), \(G_g=\Sym(\mathcal R_{g,u})\). In particular, any two prescribed rational curves can be interchanged by a loop along which all the other curves return to themselves.
\end{theorem}

Transitivity on single curves amounts to irreducibility of the universal rational Severi variety over this open.
Ciliberto and Dedieu proved this irreducibility for \(3\le g\le11\), \(g\ne10\) \cite[Thm.~2.1]{cd}.
Kemeny proved connectedness of the closure of the universal rational-curve locus for \(g>2\) \cite{kemeny}.
In a closure, distinct components can meet at reducible curves.
The genus-two case follows from Harris's monodromy theorem \cite{harris}, as observed by Zhan \cite[Thm.~1.2]{zhan}.
Zhan obtained full symmetry in genus three, and Saini in genera three and four \cite{zhan,saini}.
In genus five the curves are the \(176\,256\) rational hyperplane sections of a general intersection of three quadrics in \(\PP^5\).
Degeneration to del Pezzo surfaces gives the group in this case and in genus six \cite{firstnote}.

\subsection*{The elliptic degeneration}
Assume \(g\ge3\) and specialize the polarization to \(O+gF\) on a general elliptic K3 surface with section \(O\) and fiber class \(F\). Write \(F_1,\ldots,F_{24}\) for its nodal fibers. A rational curve then limits to a cycle
\[
                O+\sum_{i=1}^{24}m_i F_i,\qquad \sum_{i=1}^{24}m_i=g.
\]
Several sheets can have this same limit.
Once the fibers are ordered and an order is chosen for the two branches of each node, the sheets above the cycle are indexed by a partition \(\lambda_i\) of \(m_i\) at each fiber.
A partition of zero is empty.
More generally set
\[
 \Omega_c(j)=\bigl\{(\lambda_1,\ldots,\lambda_c):
                    \textstyle\sum_i|\lambda_i|=j\bigr\},\qquad
 p_c(j)=|\Omega_c(j)| ,
\]
where \(|\lambda|\) is the number of boxes of the Young diagram. The identity \(N_g=p_{24}(g)\) counts the sheets. Permuting the nodal fibers alone preserves the multiset of their multiplicities.

A collision of two fibers allows boxes to pass between them.
With the other twenty-two diagrams fixed, all fillings of the two positions of a given total size belong to one orbit.
For the action on \emph{pairs} of curves we need more.
For each positive weight there is a distinguished filling.
Given any other filling with the same outside diagrams and weight, there is a loop after which the two curves have different ordered multiplicities at the two positions (Theorem~\ref{two-positions}).
The loop may depend on the second filling.

The local calculation takes place on the pencil \(y^2=x^3+ax+bT\), \(b\ne0\), obtained by rescaling near the collision.
For one box, the two singular fibers occur at the critical points of \(y^2-x^3-ax\).
For \(m\) boxes, multiplication on the rational normalization gives a pair of \(m\)-by-\(m\) matrices.
Proposition~\ref{spectral} identifies the rational curves on the pencil with the stationary points of the corresponding trace Hamiltonian.
A residue identity forces every connected component of the stationary curve to contain the same end, indexed by the single row.
This proves connectedness.
To pass between branches meeting at a stationary point one must also move the surface.
Two variations of the pencil give the required paths away from the branch locus (Lemma~\ref{jets} and Proposition~\ref{normal}).

The two-position action gives double transitivity.
Splitting the elliptic K3 along a smooth fiber gives two sets of twelve positions.
The subgroup supported on the first half fixes all \(p_{12}(g)\) fillings supported on the second.
On the \(p_{12}(g)\) fillings supported on the first half it acts primitively with nonsolvable image.
Since \(p_{12}(g)^2\ge3N_g\), the classification of doubly transitive groups then gives \(\Alt_{N_g}\subseteq G_g\) (Proposition~\ref{group-large}).

There remains the sign.
A cusp can exchange two curves, but several exchanges above the same surface can have even product.
On a real surface with \(r\) real members, conjugation on the enumerative fiber has sign \((-1)^{(N_g-r)/2}\).
We construct a real fold at which two curves of opposite signs in the real Yau--Zaslow count appear.
At every other limiting curve, the changes in the signed and unsigned counts agree modulo four.
Since the total signed count is constant \cite{kr}, the numbers \(r_-,r_+\) on the two sides satisfy \(r_+-r_-\equiv2\pmod4\).
Comparing the two conjugations along a path gives an odd permutation.

\begin{center}
\begin{minipage}{.91\linewidth}
\small\tableofcontents
\end{minipage}
\end{center}

\section{The elliptic specialization}\label{sec:elliptic}

Several sheets of the enumerative cover can have the same limiting cycle on an elliptic K3.
In a finite cover of a neighborhood of its section and singular fibers, their lifts have distinct divisor classes.
We shall also split the elliptic K3 along a smooth fiber into two rational elliptic surfaces.
Twelve positions lie on each component, so a deformation confined to one side leaves the diagrams on the other side fixed.
We carry out the construction for $g\ge3$.

To realize the cover used in Theorem~\ref{main}, take the reduced image of the relative genus-zero stable-map space of class \(H\) in the relative linear system.
When \(\Pic(X)=\ZZ H\), the effective classes of the nonconstant components, counted with their mapping degrees, sum to \(H\).
Thus a unique component is nonconstant and its map to the image is birational.
Any contracted subtree would have an unstable leaf.
The maps on the general nodal locus are therefore the normalizations of the rational members.
Properness, generic finiteness and characteristic zero give the finite étale cover after shrinking the base.
Further shrinking leaves \(G_g\) unchanged, since loops can be moved off a proper complex analytic subset in the smooth moduli charts.

\subsection{Two rational components}\label{sub:caps}
A \emph{cap} $(Y,J,E)$ will mean the blowup of a degree-one del Pezzo surface at a smooth point of a smooth anticanonical curve.
Here $J$ is its strict transform, $E$ is the exceptional curve, and $\eta=\cO_J(J)\in\Pic^0(J)$.
Thus $K_Y=-J$, $J^2=0$, and $EJ=1$.
Blowing up the base point of the anticanonical pencil gives a rational elliptic surface with fiber $J$ and section $O=E$.
We move the point of the last blowup along $J$ to deform this elliptic surface.

In a plane marking write $h$ for the pullback of a line and $e_i$ for the nine exceptional classes.
If an irreducible curve of class $D=a h-\sum_i n_i e_i$ is disjoint from $J$, then $3a=\sum_i n_i$ and $\cO_J(D)$ is trivial.
For the nine points $p_i$ on a fixed plane cubic the differential of this last restriction, in additive coordinates on $J$, is $-\sum_i n_i\,dp_i$.
It is nonzero for any nonzero class of degree zero.
Thus on a very general cap every irreducible curve other than $J$ has positive $J$-degree.

The two components \(Y_L,Y_R\) of our Type II central fiber meet along a common smooth anticanonical curve \(J\).
Locally the smoothing has equation \(xy=t\), with a third coordinate along \(J\).
For \(t\ne0\) the crossing in each normal slice is replaced by an annulus.
The two normal bundles satisfy \(N_{J/Y_L}\otimes N_{J/Y_R}\simeq\cO_J\).

For a pair of line bundles \(L_L,L_R\) of equal degree \(d\) along \(J\), the boundary period is
\[
                 L_L|_J\otimes (L_R|_J)^{-1}\ \in\Pic^0(J).
\]
The bundles glue precisely when this period vanishes.
The component twist \((J,-J)\) preserves the period and gives the same class on a smooth fiber.
Translation of the gluing by \(p\in J\) changes the period by \(dp\), up to the sign of the chosen translation.
For \(d>0\) the derivative in \(p\) is invertible.

We use the Type II smoothing theorem of Friedman and the marked period coordinates of Alexeev and Engel \cite{friedman}, \cite[Thms.~4.16, 7.1 and \S\S7D--7E]{ae}.
In these coordinates we may vary the boundary data subject to the matching equation and prescribe the normal smoothing parameter on the polarized locus.
The line bundle extends with the chosen central representative.
These constructions commute with conjugation on a real germ.
A relatively ample central representative gives a projective smoothing locally.
When only the linear system is known to be a projective bundle, we use the following observation.

\begin{lemma}\label{compact}
Let a proper flat analytic family of smooth or normal-crossing surfaces carry a relative complete linear system forming a projective bundle near a central fiber.
At a limiting Cartier member which contains no surface component, every component of the cycle limit of integral rational members is rational.
The limiting cycle, including its multiplicities, is the fundamental cycle of the limiting Cartier member.
\end{lemma}
\begin{proof}
Near this member the universal divisor is a proper flat family of curves.
One can give the family a relative projective embedding locally on its base.
At a general smooth point of each component of the reduced central curve choose a transverse local equation.
On the possibly nonreduced Cartier curve its restriction is a nonzerodivisor.
On a small neighborhood its zero scheme is a finite Cartier slice, and remains so on nearby fibers by flatness and Weierstrass preparation.
Keep the slice away from the boundary of the neighborhood and extend its divisor by the empty divisor.
The sum of these slices defines a line bundle of positive degree on every reduced central component.
It is ample on the central curve.
A sufficiently high power embeds the nearby family by base change and openness of very ampleness.

In this embedding take a stable limit of the normalization maps, with the degree fixed by the relative hyperplane bundle \cite{fp}.
All nonconstant components of a genus-zero stable map are rational.
The pushforward of its fundamental cycle is the specialization of the cycles of the maps.
These agree on the punctured family with the cycles of the Cartier divisors, so their limits in the relative Chow space agree.
This also proves the assertion for any converging sequence, by properness after shrinking the parameter neighborhood.
\end{proof}

\subsection{One partition at each nodal fiber}\label{sub:parlabel}
Let the elliptic cap have section $O$ and twelve irreducible nodal fibers $F_i$.
A nodal fiber is topologically a sphere with two points identified.
An ordering of the two preimages of the node orients the resulting loop.
In a finite cyclic cover the fiber becomes a cycle of rational components.
A partition will specify the multiplicity of each component in a lifted divisor.

A small regular neighborhood of $O\cup\bigcup_i F_i$ retracts onto that union.
Its fundamental group is free on the twelve oriented nodal loops.
Take the cyclic cover that sends each generator to $1$ modulo $n$, where $n>4g+8$.
The cover is analytic and étale on the neighborhood, and extends over a small family of caps by taking a tube in the total family.
Choose a lift $\widetilde O$.
Over $F_i$ there is a cycle of smooth rational curves $C_{ij}$, indexed from the component which meets $\widetilde O$ using the chosen branch order.
Neighboring curves meet once, and $C_{ij}^2=-2$, since the pullback of $F_i$ has degree zero on each component.

Given partitions $\lambda_i$ of total size $m\le g$, let $s_{ij}$ count the boxes of content $j$ in $\lambda_i$ (column minus row, with both indices starting at one). The divisor
\[
 B=\widetilde O+\sum_{i,j}s_{ij}C_{ij}
\]
has a different lifted class for each tuple, as we shall verify.
Figure~\ref{fig:contents} gives the contribution of one fiber.
Reversing its orientation changes content $j$ to $-j$ and transposes the diagram.
Thus the row $(2)$ and the column $(1,1)$, which both push down to $2F_i$, can be distinguished in the cover.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,line join=round,line cap=round]
 \begin{scope}[x=.53cm,y=.53cm]
  \foreach \col/\row/\val in {0/0/0,1/0/1,2/0/2,0/1/{-1}}{
   \draw (\col,-\row) rectangle ++(1,-1);
   \node at (\col+.5,-\row-.5) {$\val$};
  }
  \node[below] at (1.5,-2.10) {$(3,1)$};
 \end{scope}
 \draw[-{Stealth[length=4pt]}] (1.85,-.54)--(2.49,-.54);
 \begin{scope}[shift={(2.78,0)},x=.53cm,y=.53cm]
  \fill[black!18] (1,-1) rectangle (2,-2);
  \foreach \col/\row/\val in {0/0/0,1/0/1,2/0/2,0/1/{-1},1/1/0}{
   \draw (\col,-\row) rectangle ++(1,-1);
   \node at (\col+.5,-\row-.5) {$\val$};
  }
  \node[below] at (1.5,-2.10) {$(3,2)$};
 \end{scope}
 \draw[-{Stealth[length=4pt]}] (4.64,-.54)--(5.28,-.54);
 \begin{scope}[shift={(7.15,-.54)},x=.90cm]
  \draw (-1.44,0)--(2.47,0) (0,0)--(0,-.88);
  \node at (-1.68,0) {$\cdots$};
  \node at (2.71,0) {$\cdots$};
  \foreach \idx/\mult in {-1/1,0/2,1/1,2/1}{
   \filldraw[fill=white] (\idx,0) circle[radius=2.3pt];
   \ifnum\idx=0\relax
    \node[below right=1pt] at (0,0) {$C_0$};
   \else
    \node[below=3pt] at (\idx,0) {$C_{\idx}$};
   \fi
   \node[above=2pt] at (\idx,0) {$\mult$};
  }
  \fill (0,-.88) circle[radius=1.8pt];
  \node[right=3pt] at (0,-.88) {$\widetilde O$};
 \end{scope}
\end{tikzpicture}
\caption{Adding the shaded corner adds one copy of \(C_0\) to the lifted divisor. The entries in the boxes are their contents. The numbers above the dual graph are the multiplicities after the addition.}\label{fig:contents}
\end{figure}

We call an integral curve on a smooth surface \emph{immersed} if its normalization map to the surface has nonzero differential at every point. Thus distinct points of the normalization may have the same image.

\begin{lemma}\label{lifted}
The divisor $B$ has arithmetic genus zero and $H^0(B,N_B)=H^1(B,N_B)=0$.
Under a small deformation of the cap it has a unique embedded deformation in the tube.
On a very general cap its image is an immersed integral rational curve in $|E+mJ|$, and different tuples give different curves.
\end{lemma}
\begin{proof}
For one partition $\lambda$ put $B_\lambda=\{\lambda_a-a:a\ge1\}$, with zero rows appended. The boxes of content $j$ occur in rows $a$ with $1\le a+j\le\lambda_a$. Counting those rows and then taking a first difference gives
\[
 \begin{aligned}
 s_j&=\#\{k\in B_\lambda:k\ge j\}-\max\{-j,0\},\\
 s_j-s_{j+1}&={\bf1}_{j\in B_\lambda}-{\bf1}_{j<0}.
 \end{aligned}
\]
Write $B'$ for a lifted divisor before a box of content $j$ is added. Its intersection with $C_j$ has one contribution from the section when $j=0$ and the remaining contributions from the fiber chain. Thus
\[
 B'\cdot C_j=\delta_{j0}+s_{j-1}-2s_j+s_{j+1}
             ={\bf1}_{j-1\in B_\lambda}-{\bf1}_{j\in B_\lambda}.
\]
Adding the box moves an occupied $j-1$ into a vacant $j$, so $B'\cdot C_j=1$.
In Figure~\ref{fig:contents} the intersection before the addition is $1+1-2+1=1$.
Since $C_j^2=-2$, it follows that $(B'+C_j)^2=(B')^2$.
The bound on $n$ keeps every occupied interval away from its translates.
Starting with the section gives $B^2=\widetilde O^2=-1$.
It meets the anticanonical divisor of the tube at a single reduced point $Q$.

If $A$ is the component added to $B'$, the exact sequence
\begin{equation}\label{eq:add}
 0\longrightarrow\cO_A(-B')\longrightarrow\cO_{B'+A}
        \longrightarrow\cO_{B'}\longrightarrow0
\end{equation}
has left term $\cO_{\PP^1}(-1)$, even when $A$ already occurs in $B'$.
In particular $H^0(\cO_B)=\CC$.
Adjunction gives $p_a(B)=0$ and $N_B=\omega_B(Q)$.
Serre duality gives $H^1(N_B)=H^0(\cO_B(-Q))^\vee=0$, and Riemann--Roch gives $H^0(N_B)=0$.
Embedded deformations of a compact Cartier divisor have tangent space $H^0(N_B)$ and obstructions in $H^1(N_B)$, obtained by comparing lifts of local equations on overlaps.
The relative Douady space consequently maps isomorphically to the base as a germ here.

Take the norm of the lifted Cartier equation down the finite cover.
Its divisor extends by the empty divisor outside the tube, since its support is compact in the interior.
On the cap its class is $E+mJ$ by specialization.
A component upstairs maps finitely to its image, and the tube omits a nonempty open part of $J$.
On a very general cap every image component has positive $J$-degree.
Their total degree, with multiplicities and mapping degrees, is one.
The divisor upstairs is therefore reduced and integral and maps birationally to its image.
An integral curve of arithmetic genus zero is smooth rational, and projection from the étale tube is an immersion along it.

Two lifts of the normalization of one image differ by a deck translation.
Specialization of the compact lifted class and the chosen horizontal component fix this translation uniquely.
The component classes in degree two of the regular neighborhood are independent, since the supporting curves meet only in points.
Finally the diagonal lengths recover $B_\lambda$ by their first differences, and its occupied integers in decreasing order recover all the rows.
This proves distinctness.
\end{proof}

\subsection{Matching the two components}
Choose the two caps with normal classes $\eta$ and $-\eta$, in additive notation on the double curve.
Let $P_L,P_R$ be the points of their exceptional curves on $J$.
Translate the identification so that $P_R=P_L+g\eta$.
If $r+s=g$, the two restrictions
\[
  (E_L+rJ)|_J=P_L+r\eta=P_R-s\eta=(E_R+sJ)|_J
\]
match.
Varying $r$ changes the pair by a component twist.
The resulting class $H$ has square $(2r-1)+(2s-1)=2g-2$ and pairs to one with a parallel copy of $J$ on a component.
In particular it is primitive.
Such a copy exists topologically since the normal bundle has degree zero.
It lies in the complement of the double curve and transports to the smoothing.

On either cap put \(L_k=\cO_Y(E+kJ)\). The exceptional curve gives \(h^0(L_0)=1\) and \(H^1(L_0)=H^2(L_0)=0\), by the divisor sequence and \(E^2=-1\). For \(k\ge1\) use
\[
 0\longrightarrow L_{k-1}\longrightarrow L_k
           \longrightarrow L_k|_J\longrightarrow0 .
\]
The last term has degree one on \(J\), hence \(h^0=1\) and \(h^1=0\).
Induction gives \(h^0(L_k)=k+1\) and vanishing in positive degrees.
Restriction onto \(H^0(J,L_k|_J)\) is surjective, also at \(k=0\) since \(E\) meets \(J\) in one point.

Write \(H_0\) for the glued bundle, \(M\) for the common restriction, and \(\iota_L,\iota_R,\iota_J\) for the three inclusions in \(X_0=Y_L\cup_JY_R\). The gluing sequence is
\[
 0\longrightarrow H_0\longrightarrow
    \iota_{L*}L_r\oplus\iota_{R*}L_s
    \xrightarrow{\,\mathrm{res}_L-\mathrm{res}_R\,}
    \iota_{J*}M\longrightarrow0 .
\]
Consequently \(h^0(H_0)=g+1\), \(H^1(H_0)=0\), and base change gives a projective bundle of linear systems near \(X_0\).
On the open where both cap sections are nonzero on \(J\), their restrictions to the one-dimensional space \(H^0(J,M)\) determine their relative scalar.
There the central linear system is locally the product of the two cap systems.

For a reduced curve singularity at $p$ let $\delta_p$ be the length of $\nu_*\cO_{\widetilde C}/\cO_C$ there, where $\nu$ is the normalization. For an integral curve the normalization sequence gives
\[
                 p_a(C)=g(\widetilde C)+\sum_p\delta_p.
\]
A node and an ordinary cusp each contribute one.
A local deformation is called \emph{equigeneric} if the sum of the $\delta$-invariants in a small neighborhood stays constant.
This formulation allows a singular point to move or to split.
The distinction between a node and a cusp enters through the differential of the normalization.

\begin{lemma}[Equigeneric deformations on a cap]\label{eqgen-imm}
Let $C\in|E+kJ|$ be an integral rational curve on a cap.
Suppose its normalization is an immersion and $C$ meets $J$ transversely at a smooth point $Q$.
The complete linear system is transverse to the local equigeneric conditions at all the singularities of $C$.
These conditions cut out a single reduced point near $C$ on the fixed surface.
\end{lemma}
\begin{proof}
In a semiuniversal equation base $V_p$ for a reduced plane curve germ, the equigeneric locus has codimension $\delta_p$ and its normalization is smooth.
It parametrizes deformations of the normalization map \cite[Thm.~II.2.59]{gls}.
At a germ with immersed branches its map to the equation base is an immersion.
To see the infinitesimal condition, write $F=0$ for the equation.
A variation $G$ lifts to a variation of the parametrization precisely when
\[
             G\circ\nu\in(F_x,F_y)\cO_{\widetilde C}.
\]
Indeed differentiating $F\circ\nu=0$ gives this equation for the two coordinate variations of $\nu$.
Multiplication by the residue generator $dx/F_y$ identifies the right side with the module generated by the coordinate differentials on the normalization.
On an immersed branch these generate all regular differentials.
The cokernel of the allowed equation directions is thus $\omega_C/\nu_*\omega_{\widetilde C}$ at the singularity, of length $\delta$ by duality for the normalization.
This also gives injectivity of the parametrization differential by the dimension formula above.

Globally the tangent space to $|C|$ is $H^0(N_C)$ since $H^1(\cO_Y)=0$.
Adjunction gives $N_C=\omega_C(Q)$.
The directions satisfying all the local conditions are therefore $H^0(\PP^1,\omega_{\PP^1}(\nu^{-1}Q))=0$.
The tangent space has dimension $k=p_a(C)=\sum_p\delta_p$, by the preceding restriction calculation.
Thus the map to the direct sum of the local quotients is an isomorphism.
The implicit function theorem gives the assertion.
\end{proof}

Apply Lemma~\ref{eqgen-imm} on both caps and then the implicit function theorem in the relative system.
A matched pair gives one locally single-valued equigeneric curve on the smoothing.
At its simple intersection with $J$ the equation is a graph in the coordinate along $J$ on $xy=t$, so the two rational normalizations join to give a smooth rational normalization.
For general $\eta$ the different splits $r+s=g$ have different contacts on $J$.
Equivalently, two distinct representatives of this kind cannot differ by a component twist without introducing a whole $J$ on one component.
Lemma~\ref{lifted} distinguishes the pairs for each split.
The number thus obtained is
\[
   \sum_{r+s=g}p_{12}(r)p_{12}(s)=p_{24}(g).
\]
By \eqref{eq:count} these are all the sheets on a general nearby surface.
An additional immersed curve for a general cap in one of these weights would give an additional sheet by pairing it with any constructed complementary curve, which is impossible.

\subsection{Moving the twenty-four fibers}\label{sub:moving}
At $\eta=0$ the two caps are elliptic and their sections meet on the double curve.
Smooth the union of their base lines, extend the fundamental line bundle of multidegree $(1,1)$, and lift the matching Weierstrass coefficients in its fourth and sixth powers.
The obstruction groups on the nodal base vanish by its normalization sequence.
This gives elliptic K3 surfaces with section, and the twenty-four simple discriminant roots remain in the original twelve neighborhoods on each side.

The smoothing to an elliptic K3 and the separate deformations of its two caps give the same labels.
We compare their cycles in the tube cover.
On a smooth elliptic member with class $O+gF$, the generic fiber has restricted class $[O]$ of degree one.
The horizontal divisor is the section.
A rational vertical image must be a singular fiber.
On the double elliptic surface one must also account for components inserted over the seam.
After semistable base change any two extensions of a generic line bundle differ by vertical divisors, whose restrictions on the original ends differ by multiples of $J$.
After removing the vertical surface components from the closure of the moving divisor, its restriction to a generic elliptic fiber on each end is still $[O]$.
Ruled components inserted over $J$ contribute no nonconstant rational image on $J$.

For this comparison we may use a projective smoothing.
A multiple of the balanced representative $O+(g/2)F$ on either end is ample for $g>2$.
It has positive square and positive degree on the section, every other horizontal curve, and each irreducible fiber.
The matching multiple extends in the polarized chart.

These observations confine the limiting rational images to the sections and the twenty-four nodal fibers.
Work in the regular neighborhood of this union in the total chart.
Properness of stable maps confines nearby images to this tube.
A genus-zero tree lifts to the tube cover, and the horizontal component fixes its deck translation.

The resulting integral two-cycle is locally constant in a family and specializes to the class of the limiting lifted cycle.
Along a disc this follows by stable base change and lifting the family near its limiting source.
More explicitly, the central source is a tree.
A lift is fixed by specifying the horizontal component, and each adjacent component has a unique lift agreeing at the joining node.
On small discs around these nodes the smoothings have image in simply connected coordinate balls.
The lifted maps thus specialize with the same component degrees.
The chains over the separated nodal fibers continue across the elliptic smoothing.
Their diagonal multiplicities therefore agree in the two descriptions.
In the calculation of Bryan and Leung the sequences which come from Young diagrams contribute one and the others contribute zero \cite[\S5, Lemmas~5.8--5.9 and Thm.~5.10]{bl}.
The preceding two-cap count also accounts for one general sheet of each label.

For equivariance, take the cover given by the abelianization of the fundamental group modulo $n$.
Over the nodal fiber at position $i$, the chain meeting the chosen lift of the section runs along the $i$th coordinate axis in $(\ZZ/n)^{24}$.
On that chain projection by summation of the coordinates recovers the cyclic calculation.
The other chains carry coefficient zero.
Permuting the fibers and reversing some of their branch orders preserve this abelian cover.
They act on the axes by the corresponding signed permutation, with the index zero fixed by the section.
Negating the content index transposes the partition.
In particular the set of occupied positions and their sizes are transported by the underlying permutation.
Compact elliptic paths can be displaced into the enumerative open with this transport.
Cover the path by finitely many successive tube charts.
There the separated lifted classes each contain just one generic sheet, so continuation on their overlaps is forced.

The twenty-four discriminant roots have monodromy \(\Sym_{24}\) \cite[Thm.~1.1]{zhan}.
To see how the loops arise, write \(A,B\) for the Weierstrass coefficients, of degrees \(8,12\) on the base line.
Evaluation at two distinct points is onto.
At either point the condition $4A^3+27B^2=0$ on the values is an irreducible cusp.
The incidence of two ordered distinct roots is locally an affine bundle over the product of the two cusp-value loci over the ordered configurations, and is therefore irreducible.
Restriction to simple roots preserves irreducibility, giving double transitivity.

At one prescribed point arrange a contact of order two with the smooth part of the cusp by choosing the two-jets.
At any other point the condition for a second repeated root has codimension at least two in the free jets, including the case $A=B=0$.
Allowing this point to vary still leaves positive codimension, so the first collision can be isolated.
A transverse perturbation exchanges just these two roots.
Double transitivity gives all transpositions.
We can consequently transport a chosen pair of positions to any other pair.

\subsection{Monodromy at two positions}\label{sub:local-monodromy}
An elliptic specialization remembers both the order of the fibers and the branch order at each node. Fix such choices once. A position means a nodal fiber in this labeling, and its weight is the size of the partition there.

If $G$ is a permutation group on $\Omega_c(g)$ and $I$ a set of positions, put
\[
 G_I=\{\sigma\in G:(\sigma x)_i=x_i\text{ for every }x\in\Omega_c(g)
                                    \text{ and every }i\notin I\}.
\]
Fixing a tuple outside $I$ leaves a set of possible fillings of $I$ on which $G_I$ acts.
An element of $G_I$ may induce different permutations for different outside tuples.
In particular it fixes, pointwise, the fillings with no boxes in $I$.
Let $u_i(x)=|x_i|$.

\begin{theorem}[Two positions]\label{two-positions}
For $g\geq3$ there is a labeling of an enumerative fiber by $\Omega_{24}(g)$ with the following properties.
For each pair $I=\{i,j\}$ and each prescribed tuple outside $I$, the group $(G_g)_I$ is transitive on its fillings.
In each such set of positive weight there is a filling $x_*$ such that, for every other filling $y$, some $\sigma\in (G_g)_I$ satisfies
\[
 (u_i(\sigma x_*),u_j(\sigma x_*))\ne
 (u_i(\sigma y),u_j(\sigma y)).
\]
\end{theorem}

Consider again the two partitions of two.
The fillings $((2),\varnothing)$ and $((1,1),\varnothing)$ have the same ordered sizes $(2,0)$.
Transitivity concerns the orbit of one filling.
Distinguishing the two requires a single loop acting on both at once.
Sections~\ref{sec:stationary}--\ref{sec:cusp} construct the loops, and Section~\ref{sec:group} uses precisely these two properties to obtain the alternating group.

\section{A curve of Calogero--Moser equilibria}\label{sec:stationary}

The local pencil has equation $y^2-x^3-ax=bT$.
Its singular fibers are the critical levels of the function $p^2-q^3-aq$ on the $(q,p)$-plane.
For one box the equations are simply $p=0$, $3q^2+a=0$.
At the critical point $q=t$ the pair of coefficients is $(a,bT)=(-3t^2,2t^3)$.
The discriminant of the pencil is thus an ordinary cusp.
A loop around $a=0$ exchanges its two critical values.
Figure~\ref{fig:realcusp} shows the real slice with $(\alpha,\beta)=(a,bT)$.
The two real forms of the node in this picture will reappear in the proof of Theorem~\ref{odd}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
  \begin{scope}[x=.94cm,y=.49cm]
    \draw[-{Stealth[length=3.6pt]},thin] (-4.33,0)--(1.0,0) node[right] {$\alpha$};
    \draw[-{Stealth[length=3.6pt]},thin] (0,-2.9)--(0,3.05) node[above] {$\beta$};
    \draw[black!65,dashed,thin] (-3,-2.7)--(-3,2.7);
    \draw[semithick,domain=-1.14:1.14,samples=101,variable=\t]
       plot ({-3*\t*\t},{2*\t*\t*\t});
    \fill (-3,2) circle[radius=1.7pt] node[above right=1pt] {$P_+$};
    \fill (-3,-2) circle[radius=1.7pt] node[below right=1pt] {$P_-$};
    \fill (0,0) circle[radius=1.2pt] node[below right=1pt] {$0$};
  \end{scope}
  \begin{scope}[shift={(2.54,.66)}]
    \draw[semithick] (-.26,-.20)--(.26,.20) (-.26,.20)--(.26,-.20);
    \node[anchor=west] at (.40,0) {$P_+\quad$crossing node};
  \end{scope}
  \begin{scope}[shift={(2.54,-.66)}]
    \fill (0,0) circle[radius=1.9pt];
    \node[anchor=west] at (.40,0) {$P_-\quad$solitary node};
  \end{scope}
\end{tikzpicture}
\caption{The discriminant of $Y^2=X^3+\alpha X+\beta$. The slice $\alpha=-3$ meets it at $P_\pm=(-3,\pm2)$. The two real curve germs are shown at the right.}\label{fig:realcusp}
\end{figure}

For \(m\) boxes the Hamiltonian becomes \(\tr(P^2-Q^3-aQ)\) on a space of matrices. Its stationary points will give the rational curves on the pencil by Proposition~\ref{spectral}. We first determine their behavior over the \(a\)-line.

\subsection{The finite cover}
Fix $m\ge1$, put $V=\CC^m$, and consider two endomorphisms $P,Q$ of $V$, a vector $i\in V$ and a covector $j\in V^\vee$. The phase space is the quotient, under simultaneous change of basis, of the stable solutions of
\[
                 [P,Q]+ij=hI,\qquad \CC\langle P,Q\rangle i=V .
\]
Here $ij$ denotes the operator $v\mapsto i\,j(v)$, and the second condition says that $i$ is cyclic for $P,Q$.
The parameter $h$ deforms the phase space, whereas $a$ will vary the Hamiltonian on it.
At $h=0$ the stable quotient is the Hilbert scheme of $m$ points in the plane.
A point of this Hilbert scheme is an ideal $I_0\subset\CC[q,p]$ with $\dim_{\CC}\CC[q,p]/I_0=m$.
The operators $Q,P$ act by multiplication by the two coordinates, $i$ is the class of $1$, and $j=0$.
In particular this description retains the local algebra when several points coincide.
For \(h\ne0\) this quotient is the Calogero--Moser space \(M_m(h)\).

The identification at $h=0$ and projectivity of the stable quotient over the affine quotient are the properties of the Jordan-quiver construction used here \cite[\S5.6]{quiver}, \cite{nak}.
For $h\ne0$ stability follows by taking the trace of the moment equation on the quotient by the span generated by $i$.
The dual argument excludes an invariant subspace in $\ker j$.
Every stabilizer is trivial, so every orbit is closed in the moment fiber, since orbits in the boundary of an orbit have smaller dimension.
The quotient at nonzero $h$ is consequently affine.
The stable family is smooth over the $h$-line.
An endomorphism in the trace annihilator of the moment-map derivative commutes with $P,Q$ and kills $i$, so is zero by cyclicity.
Taking the free quotient leaves relative dimension $2m$.

For the trace Hamiltonian \(\mathcal H_a=\tr(P^2-Q^3-aQ)\), the equations $\dot Q=2P$, $\dot P=3Q^2+aI$, $\dot i=\dot j=0$ preserve the moment equation and hence define a vector field \(V_a\) on the quotient.
A point of the quotient is stationary precisely when its motion upstairs is an infinitesimal change of basis.
Thus at a stationary point there is a unique $U\in\operatorname{End}(V)$ with
\begin{equation}\label{stat}
 [U,Q]=2P,\qquad [U,P]=3Q^2+aI,\qquad Ui=0,\quad jU=0 .
\end{equation}
The infinitesimal action is an injective bundle map of constant rank. Locally a nonvanishing maximal minor gives a left inverse, so $U$ is a regular endomorphism of the tautological bundle on the zero scheme, including at $h=0$.

\begin{lemma}\label{finite-stat}
For fixed $h\ne0$, the zero scheme $Z_m$ of $V_a$ is a reduced curve, finite and flat of degree $p_2(m)$ over $\mathbb A^1_a$.
Write $a=-3r^2$ and choose $s$ with $s^2=r$.
Near $s=\infty$ the sheets are indexed by ordered pairs of Young diagrams $(\lambda,\mu)$ of total size $m$.
\end{lemma}
\begin{proof}
First vary $a$ and $h$.
The weights of $(Q,P,i,j,h,a)$ are $(2,3,0,5,5,4)$.
The affine quotient has positive grading, since a function of the weight-zero vector $i$ invariant under scalar change of basis is constant.
The image of the zero scheme in the affine quotient is closed by projectivity.
For $a=h=0$ an invariant ideal has support at the unique zero of $2p\partial_q+3q^2\partial_p$ because the induced local flow preserves the finite support and fixes each of its points.
The Hilbert--Chow image is consequently $m[0]$.
The coordinate algebra of the reduced image modulo $(a,h)$ is finite-dimensional.
Homogeneous lifts of a basis generate that algebra over $\CC[a,h]$ by induction on degree.
The image is therefore finite over the parameter plane, and the stationary locus is proper over that plane (properness is insensitive to nilpotents).

Fix \(h\ne0\).
The zero scheme is now affine as well as proper over the \(a\)-line, hence finite.
Locally at a zero over $a_0$, the $2m$ components of the field and $a-a_0$ form a system of parameters in a smooth $(2m+1)$-fold.
They are a regular sequence.
In particular the finite curve is flat over $a$.

At $h=0$, $a=-3$ the plane field has two zeros $(c,0)$, $c=\pm1$.
Near each choose Morse coordinates $u,v$ putting its Hamiltonian $p^2-q^3+3q$, less its critical value, in the form $uv$.
Since the area form is a unit times $du\wedge dv$, the field becomes $b(u,v)(u\partial_u-v\partial_v)$, where $b$ is a unit and $b(0)=\kappa_c$, $\kappa_c^2=12c$.
Choosing the order of $u,v$ fixes the sign of $\kappa_c$.

An invariant punctual ideal is monomial in these coordinates.
Indeed it is invariant under $D_0=u\partial_u-v\partial_v$, and contains a power of the maximal ideal.
In that truncated algebra each weight space has a basis of monomials differing by powers of $uv$.
Every nonzero weight vector equals its lowest monomial times a unit.
Decomposing the ideal into weight spaces proves the assertion.
Its complementary monomials are the boxes of a Young diagram.

The torus $(u,v)\mapsto(\lambda u,\lambda^{-1}v)$ has smooth fixed locus on the smooth Hilbert scheme.
A finite invariant support near the critical point is supported at that point, where the preceding description gives isolated fixed ideals.
Thus on the length-$k$ Hilbert tangent space all weights are nonzero.
They come in opposite pairs by the symplectic form.
On $\operatorname{Hom}(I,\cO/I)$ the linearization of $bD_0$ is the linearization of $D_0$ followed by multiplication by $b$, since for $f\in I$ and $\psi\in\operatorname{Hom}(I,\cO/I)$ one has $\psi(bD_0f)=b\psi(D_0f)$.
Multiplication by $b$ has determinant $\kappa_c^{2k}$.
The determinant of the field at this point is therefore $(-12c)^k$ times a positive integer.
Tangent spaces at the two supports split.
All $p_2(m)$ zeros are simple, so each extends uniquely for small $h$ at $a=-3$, and properness excludes any further zeros there.

Finally rescale
\begin{equation}\label{eq:harmonic}
 \bar Q=Q/r,\qquad \bar P=P/r^{3/2},\qquad
 \bar h=h/r^{5/2},\qquad \bar U=U/r^{1/2}.
\end{equation}
The rescaled equations have $a=-3$, and $\bar h\to0$ at infinity.
The field in these coordinates is $r^{1/2}$ times the field at the rescaled moment.
This gives the asserted degree and the labels of the branches, with $\lambda$ over $c=1$ and $\mu$ over $c=-1$.
The finite flat algebra injects into its reduced generic fiber, proving reducedness of the total curve.
\end{proof}

\begin{example}[Two boxes]\label{ex:two}
For $m=2$ one can see the five sheets in a single equation.
On the open where $Q$ has distinct eigenvalues $q_1,q_2$, take an eigenbasis with $i=(1,1)^{\mathsf t}$ and $j=(h,h)$, as permitted by the diagonal moment equations.
Write $d=q_1-q_2$ and $\bar q=(q_1+q_2)/2$.
The moment equation gives $P_{12}=h/d$, $P_{21}=-h/d$.
The first commutator in \eqref{stat} gives $P_{11}=P_{22}=0$ and $U_{12}=U_{21}=-2h/d^2$.
The equation $Ui=0$ fixes the diagonal.
The second commutator becomes
\[
 3q_1^2+a=4h^2/d^3,\qquad 3q_2^2+a=-4h^2/d^3.
\]
Subtracting gives $\bar q=4h^2/(3d^4)$. Adding the two equations and setting $w=d^2$ gives
\[
 9w^5+12a w^4+64h^4=0 .
\]
Conversely, a nonzero root reconstructs the matrices up to interchange of the eigenvectors. The rational function
\[
                    a(w)=-\frac{3w}{4}-\frac{16h^4}{3w^4}
\]
has degree five. Thus its generic fiber accounts for every point of the stationary cover by Lemma~\ref{finite-stat}.

The five sheets have distinct descriptions at infinity.
Put \(a=-3s^4\).
The equation for \(w\) has one root with \(w\sim4s^4\) and four with \(w^4\sim16h^4/(9s^4)\).
The mean of the rescaled eigenvalues is \(\bar q/s^2\), so \(\bar q=4h^2/(3w^2)\) determines how the two boxes are distributed.
To find their shape when both lie at one support, use the trace
\[
                          \tr \bar U=\frac{\tr U}{s}=\frac{4h}{sw}.
\]
At zero rescaled moment \(\bar U\) kills \(1\).
Its commutators with multiplication by \(q,p\) make it the derivation \(b(u,v)(u\partial_u-v\partial_v)\) on the quotient algebra.
Here \(u,v\) are the Morse coordinates of Lemma~\ref{finite-stat}.
Order them so that \(\kappa_+=2\sqrt3\) and \(\kappa_-=2\mathrm{i}\sqrt3\).
A row of length two has basis \(1,u\) and trace \(\kappa_c\).
A column has basis \(1,v\) and trace \(-\kappa_c\).
This gives the individual signs in Table~\ref{tab:five}.

\begin{table}[htbp]
\caption{The five sheets for \(m=2\). The two diagrams give the local algebras at the two critical points as \(s\to\infty\).}\label{tab:five}
\centering\small
\renewcommand{\arraystretch}{1.36}
\newcommand{\tinydiagram}[1]{\vcenter{\hbox{\begin{tikzpicture}[x=.23cm,y=.23cm,line width=.42pt]
 \foreach \widthrow [count=\whichrow from 0] in {#1}{
  \foreach \whichcol in {1,...,\widthrow}{
   \draw (\whichcol-1,-\whichrow) rectangle ++(1,-1);
  }}
 \end{tikzpicture}}}}
\begin{tabular}{@{}cccc@{}}
\toprule
Diagram at \(+1\) & Diagram at \(-1\) & \(\displaystyle\lim_{s\to\infty}\tr U/s\) & Leading term of \(w\) \\
\midrule
\(\tinydiagram{2}\) & \(\varnothing\) & \(2\sqrt3\) & \(2h/(\sqrt3\,s)\)\\
\(\tinydiagram{1,1}\) & \(\varnothing\) & \(-2\sqrt3\) & \(-2h/(\sqrt3\,s)\)\\
\(\tinydiagram{1}\) & \(\tinydiagram{1}\) & \(0\) & \(4s^4\)\\
\(\varnothing\) & \(\tinydiagram{2}\) & \(2\mathrm{i}\sqrt3\) & \(-2\mathrm{i}h/(\sqrt3\,s)\)\\
\(\varnothing\) & \(\tinydiagram{1,1}\) & \(-2\mathrm{i}\sqrt3\) & \(2\mathrm{i}h/(\sqrt3\,s)\)\\
\bottomrule
\end{tabular}
\end{table}

The rational model agrees with the stationary cover over a dense open, so it also computes its generic monodromy.
The finite critical points of $a(w)$ satisfy $w^5=256h^4/9$.
They are simple and have the five distinct critical values $-15w/16$.
Thus each finite branch value gives a single transposition.

The inverse image of the complement of these values in the affine $a$-line is a sphere with finitely many points removed, hence is connected.
Based meridians about the five values generate the fundamental group of that complement.
The graph with one vertex for each sheet and one edge for each of these transpositions is therefore connected.
Edges of a connected graph generate the full symmetric group on its vertices, so the monodromy of the five sheets is $\Sym_5$.
A loop of K3 surfaces also acts on the fillings with other prescribed outside diagrams.
Its sign on the whole fiber includes all of these actions.
\end{example}

\subsection{A residue at infinity}
On the base with $a=-3s^4$ all branches at infinity are distinguished.
We call one of these unramified branches an \emph{end}.
The end indexed by $((m),\varnothing)$ is the row at the positive support.
We shall show that every connected component contains this end.
Componentwise sums of local residues are holomorphic even when stationary points collide.
At infinity the trace of $Q$ first forces some diagram on the positive support to occur in each component.
The determinant in \eqref{eq:rowtrace} isolates the single row among those diagrams.

\begin{theorem}\label{rowres}
The affine curve $Z_m$ is connected, and remains connected after the base change $a=-3s^4$.
\end{theorem}
\begin{proof}
Work on the latter base and let $B$ be a connected component. At a simple point $x$ put $J_x=\det(d_x V_a)$ and $t_x=\tr Q_x$. For any regular function $f$ on the zero scheme the sum
\[
 \mathcal T_B(f)(s)=\sum_{x\in B_s}\frac{f(x)}{J_x}
\]
extends holomorphically across every finite parameter.
Indeed take disjoint coordinate neighborhoods of the finitely many zeros of a special fiber.
Each selected neighborhood can be chosen disjoint from the other connected components.
In it the Grothendieck residue of $f\,dx_1\cdots dx_{2m}/(V_1\cdots V_{2m})$ varies holomorphically.
To see this, integrate on $\{|V_k(x,a_0)|=\delta_k,\ 1\le k\le2m\}$ for small regular radii and then perturb the parameter.
The denominators stay nonzero on the cycle and the residue is the sum of the nearby local residues.
Any two local lifts of $f$ have the same residue since their difference is in the ideal of the field.
At simple zeros change of variables gives the displayed formula.

If $|\mu|=j$, the computation of Lemma~\ref{finite-stat} gives
\[
 t_x=(m-2j)r+O(r^{-3/2}),\qquad
 J_x=(-12)^m(-1)^j r^m b_{\lambda,\mu}(1+o(1)),
 \quad b_{\lambda,\mu}>0 .
\]
Here $r=s^2$, and the error in the trace is obtained by holomorphic dependence on $\bar h=h/r^{5/2}$.
Write $A_j$ for the sum of $b_{\lambda,\mu}^{-1}$ over the ends of $B$ with this $j$.
For $0\le n<m$, $\mathcal T_B(t^n)$ tends to zero at infinity.
It is entire and hence is zero.
Taking leading coefficients gives
\[
 \sum_{j=0}^m(-1)^j(m-2j)^n A_j=0 \qquad(0\le n<m).
\]
The $m$ rows of this Vandermonde system are independent.
The $m$th finite difference kills every polynomial of degree less than $m$, so its kernel gives $A_j=C\binom mj$.
The finite flat component $B$ has positive degree and thus has an end.
Positivity gives $C>0$, in particular $A_0>0$.

Now put $F_k=[z^k]\det(Q+rI+zU)$. At every end $F_k=O(r^{m-k/2})$ by \eqref{eq:harmonic}. The preceding holomorphy argument yields $\mathcal T_B(F_k)=0$ for $k>0$. It follows, for every constant $\alpha$, that
\begin{equation}\label{eq:rowtrace}
 \mathcal T_B(\det(Q+rI))=\mathcal T_B(\det(Q+rI+\alpha sU)).
\end{equation}
At infinity the left-hand side has nonzero limit. After division by $r^m$ its numerator tends to $2^m$ when $j=0$ and to zero elsewhere. The terms for $j=0$ have the same sign and are present because $A_0>0$.

To evaluate the right-hand side, set \(\alpha=2/\kappa_+\).
The rescaled operator on the right is $\bar Q+I+\alpha\bar U$.
At zero moment $\bar Q$ is multiplication by $q$ and $\bar U$ is the plane derivation, since it kills $1$ and its commutators with multiplication by $q,p$ specify its action on the entire algebra.
On the associated graded for the maximal ideal, the diagonal entry at $u^iv^j$ is
\[
 c+1+\alpha\kappa_c(i-j).
\]
A nonempty negative-support block has zero constant entry.
A positive-support diagram containing $v$ has a zero entry as well.
This leaves exactly one diagram of total size $m$, the positive row $1,u,\ldots,u^{m-1}$, with entries $2,4,\ldots,2m$ (Figure~\ref{fig:rowres}).
Equality \eqref{eq:rowtrace} forces its end to belong to $B$.
Two disjoint components cannot contain this same end.
Connectedness descends to the original curve by surjectivity.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,line join=round]
 \newcommand{\drawresidue}[3]{%
  \begin{scope}[shift={(#1,0)},x=.48cm,y=.48cm]
   \foreach \widthrow [count=\whichrow from 0] in {#2}{
    \foreach \whichcol in {1,...,\widthrow}{
     \pgfmathtruncatemacro{\entry}{2*(\whichcol-\whichrow)}
     \ifnum\entry=0\relax
      \fill[black!18] (\whichcol-1,-\whichrow) rectangle ++(1,-1);
     \fi
     \draw (\whichcol-1,-\whichrow) rectangle ++(1,-1);
     \node at (\whichcol-.5,-\whichrow-.5) {$\entry$};
    }}
   \node[above,anchor=south west,inner xsep=0pt] at (0,.10) {$#3$};
  \end{scope}}
 \drawresidue{0}{4}{(4)}
 \drawresidue{2.54}{3,1}{(3,1)}
 \drawresidue{4.62}{2,2}{(2,2)}
 \drawresidue{6.24}{2,1,1}{(2,1,1)}
 \drawresidue{8.23}{1,1,1,1}{(1^4)}
\end{tikzpicture}
\caption{Diagonal entries of \(\bar Q+I+(2/\kappa_+)\bar U\) at the positive support in weight four.
Every diagram with a second row contains the monomial \(v\), whose diagonal entry is zero.
The single row contributes \(2\cdot4\cdot6\cdot8\).}\label{fig:rowres}
\end{figure}

\begin{lemma}\label{sepstat}
At a sufficiently large oriented base point, let $x_*$ be the positive row. For each other sheet $y$, some loop in the regular part of the oriented $a$-cover carries $x_*,y$ to sheets with different ordered support sizes.
\end{lemma}
\begin{proof}
At the chosen base point we label sheets by their continuations to infinity.
Suppose that $x_*$ and a distinct sheet $y$ have equal support sizes after every loop.
Take the component of the unramified cover of ordered pairs through $(x_*,y)$ and complete its normalization.
Every end of this component has equal corresponding sizes, since its fiber at the chosen base point is a monodromy orbit.
Thus $t_1-t_2=O(r^{-3/2})$ at every end.
It is regular at finite points and vanishes identically.

For $H=\mathcal H_a$ the part of its differential in the $P,Q$ directions along a stationary branch is
\[
 \tr\bigl([U,Q]\,dP-[U,P]\,dQ\bigr)=-\tr(U\,d[P,Q])=0
\]
by the moment equation and $Ui=jU=0$. Thus $dH=-t\,da$ there and $H_1-H_2$ is constant on the component. Cyclicity of trace in \eqref{stat} gives
\[
 h\tr U=3\tr(Q^3)+at=-2\tr(P^2),\qquad
 H=-\tfrac56h\tr U-\tfrac23at.
\]
Hence the difference of the two traces of $U$ is constant.
At the end of $x_*$ both diagrams are supported at $+1$, and the leading coefficient of $\tr U/s$ is $\kappa_+\sum(i-j)$.
Among diagrams of size $m$ this sum is uniquely maximal for the row.
Indeed in a standard filling the content of the $k$th box is at most $k-1$, strictly less for a box below the first row.
The two leading coefficients must coincide.
Both sheets would then be the same unramified end, contrary to their distinctness.
\end{proof}

\section{The spectral curve}\label{sec:spectral}

For an integral curve on the affine pencil, the function field is generated by $x$ and $y$.
When $x$ is nonconstant, multiplication by $y$ in this field has a matrix over $\CC(x)$ whose characteristic equation recovers the curve.
The condition at infinity will put this matrix in the particular form \eqref{eq:A} and will account for the rank-one term $ij$ in the moment equation.

Fix $b\in\CC^*$ and put $h=b$.
The affine surface $y^2=x^3+ax+bT$ is a plane with coordinates $x,y$.
Its projection to $T$ compactifies to a Weierstrass pencil with fundamental line bundle $\cO_{\PP^1}(1)$.
At infinity, in coordinates $x_0=x/T^2$, $y_0=y/T^3$, the cubic is $y_0^2=x_0^3$.
Its smooth locus has additive group coordinate $x_0/y_0=Tx/y$, zero at the origin of the pencil.
Contract the zero section and blow up the smooth point $P_*$ of this cubic with additive coordinate one.
Write $E$ for the new exceptional curve and $J$ for the anticanonical cubic on the resulting surface.
We use the Weierstrass contraction at the cusp throughout.
On a resolution, the anticanonical fiber means its total pullback.
The curves considered below are disjoint from the exceptional components there.
Near the curves the form
\[
     b\frac{dx\wedge dT}{2y}=dx\wedge dy
\]
has a simple pole along $J$ and no zero. A blowup at a smooth point of the polar curve removes its pole along the exceptional curve.

\begin{proposition}[Spectral correspondence]\label{spectral}
For $m\ge2$ and every finite $a$, the stationary points of \eqref{stat} at moment $b$ correspond bijectively to the integral rational curves in $|E+mJ|$ with nonzero restriction to $J$.
Such a curve meets $J$ at the smooth point $Q_*$ of additive coordinate $1-m$, with intersection multiplicity one.
The map from stationary points to equations of curves is algebraic.
\end{proposition}

There are two points at infinity to distinguish.
The multiplicity $m-1$ at $P_*$ accounts for all but one of the poles of $T$, counted with their orders.
The one remaining pole lies over $Q_*$.
On the rational normalization it picks out a point $o$, and hence an affine coordinate with pole there.
These data will give the matrices in one direction of the correspondence.
In the converse direction the rank-one condition will recover the same distinguished pole and force the normalization to be rational.

\subsection{The conditions at infinity}
On the contracted pencil a section of $E+mJ$ is represented by an anticanonical section of degree $m$ vanishing to order at least $m-1$ at $P_*$.
The dimension of the linear system is $m$.
Adding $J$ successively to $E$ increases the space of sections by one at each addition, since the restriction has degree one on the integral cubic and has vanishing $H^1$.
These computations can be made on the contracted surface, or by pullback, since its rational double point is rational.
The origin of the pencil cuts out the degree-one anticanonical class on the infinity cubic.
Thus a section with nonzero restriction there cuts out $(m-1)P_*+Q_*$, where the group law gives $Q_*=1-m$.
In particular the section is nonzero at the cusp.
In the affine parametrization $x_0=v^2$, $y_0=v^3$, its restriction, normalized to have value one at the cusp, is $(1-v)^{m-1}(1+(m-1)v)$.

On the elliptic model an integral such curve has multiplicity exactly $m-1$ at $P_*$.
Indeed its intersection number there with the infinity fiber is $m-1$, an upper bound for its multiplicity, and the imposed blowup condition is the reverse bound.
On each branch the vanishing order of $1/T$ consequently equals the branch multiplicity, and $Tx/y-1$ vanishes to at least this order.
It follows that $T-y/x$ is regular at the places over $P_*$.
The top elliptic pole coefficient is a nonzero constant, since the restriction just described does not vanish at the origin of the pencil.
Thus the multisection avoids the zero section over finite $T$, and $x,y$ have no poles there.

\subsection{Multiplication on the normalization}
Suppose the curve has rational normalization.
Let $D=(T)_\infty$, an effective divisor of degree $m$, let $o$ be the simple pole over $Q_*$, and put $L=\cO_{\PP^1}((m-1)o)$ and $V=H^0(L)$.
Near $D$ the function $\zeta=x/y$ is a local equation for $D$ as a Cartier divisor, including its multiplicities.
The functions $x,y$ have pole divisors $2D,3D$.
The equation gives $x-\zeta^{-2}=O(\zeta^2)$.
The bundle \(L(-D)\) has degree \(-1\), so its two cohomology groups vanish.
Restricting sections gives the isomorphisms
\[
 V\xrightarrow{\ \sim\ }H^0(D,L|_D),\qquad
 H^0(L(D))\xrightarrow{\ \sim\ }H^0\bigl(L(D)/L(-D)\bigr).
\]
For \(v\in V\), the second isomorphism singles out a section \(w(v)\) by the prescription \(w(v)-v/\zeta\in L(-D)\) near \(D\). Thus both the polar part and the constant term of \(w(v)\) at \(D\) are fixed.

For \(k\ge1\), restriction and multiplication by \(\zeta^k\) identify the successive quotient with the same \(m\)-dimensional space,
\[
 \frac{H^0(L(kD))}{H^0(L((k-1)D))}
       \ \xrightarrow[\;\zeta^k\;]{\ \sim\ }\ H^0(D,L|_D).
\]
Here \(H^1(L((k-1)D))=0\) by its degree.
In layer \(k=2j\) the sections \(x^jv\) have leading coefficient \(v|_D\), since \(x\zeta^2=1\) on \(D\).
In layer \(k=2j+1\) the sections \(x^jw(v)\) have that same coefficient.
Induction on pole order therefore shows that a basis of \(V\) and its image under \(w\) freely generate over \(\CC[x]\) the sections of \(L\) above the finite \(x\)-line.

Multiplication by $y$ in these blocks has the form
\[
 \begin{pmatrix}P&x^2I+xR+S\\xI-Q&P'\end{pmatrix}.
\]
In fact $yv-xw(v)\in H^0(L(D))$ and $yw(v)-x^2v\in H^0(L(2D))$ by the jet prescription.
Multiplication by $y^2-x^3-ax=bT$ sends $V$ into $H^0(L(D))$.
The coefficients of the positive powers of $x$ in the first column of blocks therefore vanish.
The upper block gives $R-Q=0$, $S-RQ-aI=0$, and the lower gives $P+P'=0$.
Hence the multiplication matrix is
\begin{equation}\label{eq:A}
 A(x)=\begin{pmatrix}
 P&x^2I+xQ+Q^2+aI\\ xI-Q&-P
 \end{pmatrix}.
\end{equation}
The lower-left block of \(M_T=(A^2-x^3I-axI)/b\) is \(K=[P,Q]/b\).
Under the restriction \(V\simeq H^0(D,L|_D)\), this block records the leading pole of \(Tv\), hence acts by \(T\zeta\) on \(D\).
Write \(D=D_P+o\), with \(D_P\) the full polar divisor over \(P_*\).
Regularity of \(T-\zeta^{-1}\) there gives \(T\zeta=1\) on \(D_P\) with its multiplicities.
At \(o\) the value is \(1-m\).
Thus
\[
 H^0(D,L|_D)=H^0(D_P,L|_{D_P})\oplus L|_o,\qquad
                 K=I-m\Pi ,
\]
where \(\Pi\) projects onto the second summand. The one pole at \(o\) accounts for the rank of \(\Pi\).

Choose an affine coordinate $z$ with only pole $o$ and $(z\zeta)(o)=1$. Then $T+mz-\zeta^{-1}$ is regular along $D$. By the principal parts just used, multiplication by $T+mz$ has the form
\[
 \begin{pmatrix} U&xI+B_0\\ I&U'\end{pmatrix}.
\]
Comparing blocks in its commutator with \eqref{eq:A} gives $U'=U$, $B_0=2Q$, $[U,Q]=2P$, and $[U,P]=3Q^2+aI$.
Jacobi's identity gives $[U,\Pi]=0$.
Adding a constant to $z$ makes $U$ zero on $\operatorname{im}\Pi$.
Factor $bm\Pi=ij$.
Then $Ui=jU=0$ and $[P,Q]+ij=bI$.
Any two such factorizations differ by the action of a scalar, so this constructs a well-defined stationary point.

\subsection{Integrality and rationality of the spectral equation}
Conversely take a stationary point and form $A$ from \eqref{eq:A}. Write
\[
 B=\begin{pmatrix}U&xI+2Q\\I&U\end{pmatrix},\qquad
 S=(P^2-Q^3-aQ)/b,\qquad C=(U-S)/m.
\]
The stationary equations imply $AB=BA$. With $\Pi=ij/(bm)$ and $K=I-m\Pi$, multiplication gives
\begin{equation}\label{eq:TZ}
 \begin{split}
 M_T&=\frac{A^2-x^3I-axI}{b}
       =\begin{pmatrix} S&xK+KQ+QK\\ K&S\end{pmatrix},\\
 Z&=\frac{B-M_T}{m}
       =\begin{pmatrix} C&x\Pi+Q\Pi+\Pi Q\\ \Pi&C\end{pmatrix}.
 \end{split}
\end{equation}
A factor of the spectral equation \(\det(yI-A(x))=0\) would give a subdivisor on the generic elliptic fiber. We determine the possible limits of its points on the cubic at infinity.

Put $x=v^{-2}$ and conjugate by $\operatorname{diag}(I,vI)$, with its inverse on the left. At $v=0$ the limits of $v^3A$ and $vM_T$ are respectively
\[
 \begin{pmatrix}0&I\\I&0\end{pmatrix},\qquad
 \begin{pmatrix}0&K\\K&0\end{pmatrix}.
\]
The two sign spaces of the first matrix extend analytically by spectral projections and are preserved by the second.
On either sign space the second has semisimple limit with eigenvalues $1,1-m$ multiplied by that same sign.
For a matrix varying by $O(v)$ from a diagonalizable matrix, the eigenvalues are within $O(v)$ of its spectrum, by the resolvent bound.
Thus at a place with pole order $e$ for $x$, the orders of pole of $y,T$ are $3e/2,e/2$.
In particular $e$ is even.
With each branch counted by its multiplicity in the equation and its pole order for $T$, the additive coordinates $Tx/y$ at infinity are
\begin{equation}\label{eq:multiset}
   \underbrace{1,\ldots,1}_{m-1},\quad 1-m .
\end{equation}
Indeed both signs above $v=0$ occur over the $x$-line, where a branch contributes $e$ eigenvalues, twice its pole order for $T$.
The same estimates give $T-y/x=O(1)$ at the unit coordinates.
At finite $x$ both $y$ and $T$ are integral over $\CC[x]$.

The generic elliptic fiber has Mordell--Weil group zero over \(\CC(T)\).
To see this, resolve the pencil $y^2z-x^3-axz^2=bTz^3$ in the plane.
Two general members are smooth at their common flex and have intersection multiplicity nine there.
Each blowup lowers their contact multiplicity by one, giving nine successive simple base points.
On the generic elliptic curve the line class restricts to $3[0]$, and each total exceptional class to $[0]$.
These generate the Picard group of the surface.
The closure of a rational point would therefore restrict to $[0]$ in degree one, proving the assertion.

It follows that every subdivisor of the generic spectral divisor defined over $\CC(T)$ has sum zero in the elliptic group.
After a finite extension splitting the points, they all specialize to the smooth group locus of the infinity cubic.
Specialization there respects addition in the indicated coordinate.
No nonempty proper submultiset of \eqref{eq:multiset} sums to zero.
Every irreducible component has positive degree over $T$, since it meets $x=\infty$ where $T$ has a pole.
A proper factor or a repeated factor would give just such a submultiset.
The spectral polynomial is consequently irreducible and reduced.

Write \(K_0\) for the function field of the spectral curve.
Its degree over \(\CC(x)\) is \(2m\), so the space on which \(A\) acts is one-dimensional over \(K_0=\CC(x)[A]\).
The centralizer of \(A\) is therefore \(K_0\).
In particular the commuting matrix \(Z\) acts by multiplication by some \(z\in K_0\).

To see that \(z\) is a coordinate, put \(D'=z'I-C\), with \(z'\) an indeterminate. The Schur complement in \eqref{eq:TZ} gives
\[
 \det(z'I-Z)=\det(D')^2
 \left[1-\tr\!\left((D')^{-1}(x\Pi+Q\Pi+\Pi Q)(D')^{-1}\Pi\right)\right].
\]
Here the operator inside the trace has rank at most one. This expression is linear in \(x\), with coefficient
\[
 -\det(D')^2\bigl(\tr((D')^{-1}\Pi)\bigr)^2\ne0,
\]
since \(\Pi\) has rank one and \(\tr((D')^{-1}\Pi)=1/z'+O((z')^{-2})\).

The characteristic polynomial of multiplication by \(z\) on \(K_0\) is its monic minimal polynomial over \(\CC(x)\) raised to the power \([K_0:\CC(x,z)]\).
The minimal polynomial has coefficients in \(\CC[x]\), by integrality of \(z\) and integral closedness of that ring.
Degree one in \(x\) forces the power to be one.
It also expresses \(x\) as a rational function of \(z\).
Hence \(K_0=\CC(z)\).

The expansion of $vZ$ in the same two sign spaces gives a nonzero leading term only at $Q_*$ (the nonzero eigenspace of $\Pi$). At the other places $z=O(1)$ by semisimplicity of this limit. Thus $z$ has its one simple pole at $o$.

The spectral curve on the elliptic model has degree \(m\) over the base, avoids the zero section and meets the infinity fiber only in its smooth locus.
Its sum on the generic fiber is zero, so its class differs from $m(O+F)$ by a vertical class.
It is orthogonal to the exceptional curves contracted to the cusp of the Weierstrass model.
A vertical class with this property is a multiple of $F$, by negative definiteness of the exceptional intersection matrix and irreducibility of the finite fibers.
Intersecting with $O$ makes that multiple zero.
At $P_*$ the estimate $T-y/x=O(1)$ gives equality of multiplicity and intersection order, hence multiplicity $m-1$.
Contracting $O$ and blowing up $P_*$ gives a member of $|E+mJ|$ with the stated intersection at $Q_*$.

\subsection{Recovering the matrices}
Over the finite \(x\)-line the module \(M=\CC[x]^{2m}\) is stable under \(z\). Write \(x=A_1(z)/A_2(z)\) in lowest terms. Choose \(g_1,g_2\in\CC[z]\) with \(g_1A_1+g_2A_2=1\). Division by \(A_2\) gives \(1/A_2=g_1x+g_2\), whence
\[
                \CC[x,z]=\CC[z,1/A_2].
\]
This is the coordinate ring of the normalization above the finite line.
Indeed the pole of \(z\) lies over \(x=\infty\), and the other removed points are exactly the zeros of \(A_2\).
Over this ring the torsion-free rank-one module \(M\) is a line bundle.
It remains to extend it above \(x=\infty\).

At infinity write $s=1/x$, $R=\CC[[s]]$, and take lattices
\[
 M_0=R^m\oplus sR^m,\qquad M_1=R^m\oplus R^m,\qquad
 M_{j+2}=s^{-1}M_j.
\]
Let \(\theta=A/x\) and \(\zeta=\theta^{-1}\). In the original block coordinates,
\[
 \theta=\begin{pmatrix}
     sP&s^{-1}I+Q+s(Q^2+aI)\\ I-sQ&-sP
 \end{pmatrix}.
\]
Relative to the indicated lattice bases of \(M_j,M_{j+1}\) for \(j=0,1\), its reduction modulo \(s\) interchanges the two blocks. Thus
\[
         \theta M_j=M_{j+1},\qquad \zeta^2M_0=sM_0 .
\]
Periodicity gives the first equality for all \(j\).
Formula~\eqref{eq:TZ} gives \(ZM_j\subset M_{j+1}\), and \(Z\zeta\) induces \(\Pi\) on \(M_0/\zeta M_0\).
Since \(Z\) commutes with \(\zeta\), the same endomorphism acts on the next layer.
The \(s\)-adic and \(\zeta\)-adic topologies agree by the second equality.

Hensel decomposition for the two distinct residual eigenvalues \(0,1\) of \(Z\zeta\) splits \(M_0\).
On the zero summand \(Z\zeta\) takes values in \(\zeta M_0\), so \(Z\) preserves that summand.
On the other summand \(Z\zeta\) is invertible, so \(Z^{-1}\) preserves it.
Decompose the first summand further by the residue values \(z_i\) of \(Z\).
Since the function field is \(\CC(z)\), each \(z_i\) determines one place, with uniformizer \(z-z_i\).
This uniformizer acts topologically nilpotently on its lattice, which is complete and therefore admits the action of \(\CC[[z-z_i]]\).
At the remaining place the same argument applies to \(1/z\).
The lattice \(M_0\) is thus a rank-one module over the full integral closure of \(R\).

The extended line bundle on $\PP^1_z$ has direct image $\cO^m\oplus\cO(-1)^m$ on $\PP^1_x$, by the definition of $M_0$.
Its Euler characteristic is $m$, hence its degree is $m-1$, as required.
The global sections are the first-block constants.
For a first-block constant $v$, the difference between $\theta v$ and the corresponding second-block constant is $(sPv,-sQv)\in sM_1=\zeta M_0$.
This is precisely the defining jet of $w(v)$.
Thus the earlier construction recovers $P,Q$ up to a common change of basis.
The freedom to add a constant to $z$ is removed by $U\Pi=0$.
In the opposite direction multiplication by $y$ on the recovered function field has the original spectral equation, which is monic of degree $2m$.
Finally its determinant is polynomial in the entries and invariant under change of basis, so the map to equations is algebraic.
This proves Proposition~\ref{spectral}.

\begin{corollary}\label{ends}
An end labeled $(\lambda,\mu)$ specializes, in the rescaled Weierstrass chart, to the two finite fibers $b\bar T=2,-2$ with respective multiplicities $|\lambda|,|\mu|$.
\end{corollary}
\begin{proof}
Set $\bar x=x/r$, $\bar y=y/r^{3/2}$ and $\bar T=T/r^3$.
The rescaled surface is $\bar y^2=\bar x^3-3\bar x+b\bar T$.
At zero rescaled moment the two matrices commute.
On a local algebra of length $k$ they are simultaneously triangular with diagonal entries $0,c$, where $c=\pm1$.
The characteristic equation there is
\[
 \bigl(\bar y^2-(\bar x-c)(\bar x^2+c\bar x+c^2-3)\bigr)^k=(b\bar T-2c)^k.
\]
Applying this at both supports gives the multiplicities.
\end{proof}

\section{Continuation through a cuspidal fiber}\label{sec:cusp}

Theorem~\ref{rowres} gives a connected curve of equilibria \(Z_m\).
To obtain the permutations in Theorem~\ref{two-positions} we must continue sheets away from the branch locus.
The family $u^2=a^2+\tau$ illustrates the issue.
At $\tau=0$ two lines meet over $a=0$, and continuation along the punctured $a$-line fixes each line.
For a fixed $\tau\ne0$, a loop about either simple root of $a^2+\tau$ exchanges the two sheets.
The intersections of the components of $Z_m$ need not have this local form.
Proposition~\ref{normal} uses variations of the surface to join the sheets through the complement of the branch locus.

On one elliptic cap bring two nodal fibers together to form a cuspidal fiber (Kodaira type II).
The other ten nodal fibers stay apart.
We fix partitions $\sigma_i$ there and allow $m$ boxes on the colliding pair, so the weight of the cap is $M=m+\sum_i|\sigma_i|$.
Downstairs the relevant divisor has arithmetic genus $M$.
On the tube cover the prescribed diagrams can be included in the divisor class, just as in Lemma~\ref{lifted}.
Its arithmetic genus upstairs is only $m$, so it suffices to impose $m$ units of $\delta$ near the active fibers.
We first assume $m\ge2$.

\subsection{A family with the ten outside partitions prescribed}
Let $F_*$ be the cuspidal fiber, $F_i$ the nodal fibers, $O$ the section, and $J$ a smooth fiber at infinity.
Take a finite étale tube cover as in Section~\ref{sub:parlabel}, unwinding the ten nodal loops to length greater than $4M+8$.
The cuspidal cubic is topologically a sphere, and the elliptic surface over a sufficiently small disc about its critical value retracts to that cubic.
We may include this entire neighborhood in the tube.
Each of its lifts maps isomorphically to it.
On the lift meeting $\widetilde O$ put
\begin{equation}\label{eq:prescribed}
 D=\widetilde O+m\widetilde F_*+\sum_{i,j}s_{ij} C_{ij},\qquad
 s_{ij}=\#\{\text{boxes of content }j\text{ in }\sigma_i\}.
\end{equation}
Before adding the $C_{ij}$ the square is $2m-1$.
Each box leaves the square unchanged.
As in Lemma~\ref{lifted}, $D$ meets the inverse image of $J$ in one reduced point $Q$.
For an added cuspidal fiber the kernel in \eqref{eq:add} has degree $-1$ on an integral curve.
For an added nodal-fiber component it is $\cO_{\PP^1}(-1)$.
Constants extend, giving $H^0(\cO_D)=\CC$.
Adjunction and duality give
\[
 p_a(D)=m,\qquad N_D=\omega_D(Q),\qquad
 h^0(N_D)=m,\quad H^1(N_D)=0 .
\]
Thus the relative Douady germ is smooth of relative dimension $m$. The norm of its compact divisor gives a holomorphic family in $|E+MJ|$ on the cap.

Choose an affine base coordinate $v$ vanishing at $F_*$. On the original elliptic surface we may vary the $m$ fibers near $F_*$ freely. Their norm equations in the base are
\[
 K(v)\prod_{j=1}^m(v-v_j),\qquad
 K(v)=\prod_i(v-v(F_i))^{|\sigma_i|},\qquad K(0)\ne0 .
\]
Normalize the coefficient of $v^m$ to one.
At $m[0]$ the differential on the lower coefficients of the monic polynomial is multiplication by $K(v)/K(0)$ modulo $v^m$.
This is invertible, and the dimension just computed is $m$.
The lower coefficients are therefore local coordinates on the relative Douady germ, also on nearby surfaces.

\subsection{The rescaling}
In a Weierstrass equation, the constant coefficient of \(x\) separates the two critical values of the pencil. Its slope with respect to the base gives a second surface variation. We keep both in the family
\begin{equation}\label{eq:origsurface}
 \begin{split}
 y^2&=x^3+A(v)x+B(v),\\
 A(v)&=\epsilon^4a+dv+\sum_{i=2}^4 A_iv^i,\qquad
 B(v)=bv+\sum_{i=2}^6B_iv^i .
 \end{split}
\end{equation}
Here $b\ne0$, $a$ ranges in a bounded region, and $d$ is near a general $d_0$.
The other coefficients are chosen generally.
At $\epsilon=0$ there is a type II fiber at zero and ten further simple roots of the discriminant, by independent evaluation of values and first jets away from zero.
The infinity cubic stays smooth and fixed.
On it choose $P'$ near the origin by $x'_0/y'_0=\epsilon^5$, where $x'_0=x/v^2$, $y'_0=y/v^3$.
Contract the section and blow up $P'$.
This is a smooth family of compact caps.
At the cusp the original surface is smooth because $b\ne0$.

Set $v=\epsilon^6 T$, $x=\epsilon^2 X$, $y=\epsilon^3 Y$. In the new Weierstrass equation the coefficients are
\begin{equation}\label{eq:scaled}
 a+d\epsilon^2 T+\sum_{i=2}^4 A_i\epsilon^{6i-4}T^i,\qquad
 bT+\sum_{i=2}^6 B_i\epsilon^{6i-6}T^i .
\end{equation}
The marking now has $X_0/Y_0=1$, since $x'_0/y'_0=\epsilon^5 X_0/Y_0$.
At $\epsilon=0$ it is the smooth point $P_*$ of Section~\ref{sec:spectral}.
On the rescaled model we may regard $s=d\epsilon^2$ as an independent coefficient of $T$ before restricting to the given family.
On the charts meeting a spectral curve both the surface and the blowup at the marking vary holomorphically in these parameters.

Choose an adapted basis $\ell_j$, $0\le j\le M$, of the spaces of sections of $E+jJ$, nested by multiplication by the seam section.
On the finite chart it consists of polynomials in $T,X,Y$ of weighted degree at most $j$ for the weights $(1,2,3)$, with $Y$-degree at most one.
This follows from the Weierstrass anticanonical ring of the contracted pencil and vanishing of order $j-1$ at the marking for $j\ge1$.
Normalize the $T^j$ coefficient to one.
At the central infinity cubic this coefficient is the value at its cusp, which is nonzero by the restriction divisor $(j-1)P_*+Q_j$, $Q_j=1-j$, for a top section.
For $j=0,1$ take $1,T$.
The restriction sequences of Section~\ref{sec:spectral} and base change give these choices holomorphically in the independent parameters.

Back on the original family,
\[
 \ell'_j(v,x,y)=\epsilon^{6j}
       \ell_j(v/\epsilon^6,x/\epsilon^2,y/\epsilon^3)
\]
is holomorphic and specializes to $v^j$.
Indeed a monomial $T^kX^\alpha Y^\beta$ acquires the exponent $6j-6k-2\alpha-3\beta$, strictly positive except for $T^j$.
Vanishing at the moving blowup center extends by continuity of the jets.
These sections form a basis on the original family.
In it, normalize the $\ell'_m$ coefficient to one.
The coefficients $u_0,\ldots,u_{m-1}$ are local coordinates on the prescribed family, and the coefficients of $\ell'_j$ for $j>m$ are holomorphic functions $h_j(u,a,d,\epsilon)$.
Set $u_j=\epsilon^{6(m-j)}c_j$.
After dividing by the common power of $\epsilon$, the norm equation off $J$ is
\begin{equation}\label{eq:localfamily}
 F=\ell_m+\sum_{j<m}c_j\ell_j+
      \sum_{j>m}\epsilon^{6(j-m)}h_j(u,a,d,\epsilon)\ell_j .
\end{equation}
It holds also near the exceptional curve off $J$, by trivializing the seam section. In the complete system the central equation has the additional component $(M-m)J$.

At $\epsilon=0$ the free coefficients give the entire monic system $|E+mJ|$ independently of the ten partitions.
A second consequence of \eqref{eq:localfamily} is the relative order of the two variations.
The slope $s=d\epsilon^2$ enters the surface equation in order two.
Every occurrence of $d$ other than through $s$ occurs in a summand of order at least six.
In independent-$s$ coordinates the column $\epsilon^{-2}\partial_d$ on the punctured family thus extends to the $s$-derivative of the limiting family.

\subsection{Where the singularities lift}
Fix a point of $Z_m$ above a finite value $a_0$, and let $C$ be its spectral curve.
By Proposition~\ref{spectral} its total $\delta$ is $m$.
Take disjoint small balls in the smooth target about its singular points, including any on the exceptional curve.
They are disjoint from $J$ because $C$ meets $J$ simply.
We will impose the full local $\delta$ in each ball on the family \eqref{eq:localfamily}.

The norm can acquire a singularity from an intersection between two distinct sheets of the tube cover.
Such an intersection contributes no genus defect upstairs.
We show that in each of the chosen balls the equation of the norm is already the equation on a single sheet.
Away from the exceptional curve the coefficient of $\ell_0$ has nonzero equation derivative.
On $E\setminus J$ the coefficient of $\ell_1$ serves the same purpose.
Indeed $|E+J|$ pulls back the anticanonical pencil and $T$ is nonzero at the smooth marking $P_*$ on its infinity member.
Both coefficients are free for $m\ge2$.

After shrinking the ball, the same derivative stays nonzero for small $\epsilon\ne0$.
The universal incidence is a smooth connected graph, solving for that coefficient over the ball and the remaining coefficient variables.
In particular its projection covers a sufficiently small ball.
One can first enlarge the coefficient neighborhood slightly before choosing the ball.
Each point of the ball therefore belongs to a norm divisor, hence lies in the tube over which the cover is defined.
Trivialize the cover on this ball.
The lifted divisors on its separate copies add up to a reduced irreducible graph in the universal incidence.
Exactly one copy contributes the graph.
This proves the assertion, also at a singularity on $E$.

For a general original cap the lifted divisor is integral and projects birationally to its image, by the $J$-degree-one argument of Lemma~\ref{lifted}.
To check generality, retain the unused coefficients in \eqref{eq:origsurface} as parameters.
A general nearby Weierstrass presentation with a simple zero of $B$ has this form after choosing that zero as base origin and a frame.
For $\epsilon\ne0$ the constant $A(0)$ is free, and the fifth power used to choose the marking covers a neighborhood of the origin on the fixed smooth cubic.
The nontrivial period hyperplanes excluding curves disjoint from $J$ can therefore be avoided.
After the total $\delta=m$ has been imposed in the balls upstairs, the lifted curve is rational by adjunction.
The ten outside diagrams are unchanged since its compact class is that of \eqref{eq:prescribed}.
Openness of integrality in this proper flat family, and of immersion on a family of normalized curves, permits compact paths in the regular part to be displaced to the common general locus.
Equivalently one keeps the unused coefficients free throughout, since only finitely many weights and paths will be required.

\subsection{Two surface variations at a ramification point}
Let $f:\PP^1\to C\subset Y$ be the normalization.
In smooth surface coordinates $x,y$ the two components of $df$ have a common zero divisor $R$.
Thus the coefficient at a point is the minimum of the vanishing orders of $d(x\circ f)$ and $d(y\circ f)$ there.
This divisor measures the failure of the normalization map to be an immersion.
For example the parametrization $(z^2,z^3)$ of an ordinary cusp contributes one to $R$, whereas the two branches of a node contribute zero.
Its support is away from $o=f^{-1}(Q_*)$, where the intersection with $J$ is transverse.
The central surface in the following calculation has equation $y^2=x^3+a_0x+bT$.
We vary it in the family $y^2=x^3+(a+sT)x+bT$.
The fiber variable $z$ below is an affine coordinate on the normalization.

Since \(\deg\omega_{\PP^1}(o)=-1\), the connecting map identifies its sections on a length-\(e\) divisor \(D_0\) with \(H^1(\omega_{\PP^1}(o-D_0))\).
For \(e=2\) the data are either values at two points or a value and a first derivative at one point.

\begin{lemma}\label{jets}
Let $D_0\le R$ have length $e=1$ or $2$. The Kodaira--Spencer classes of the $a$ and $s$ directions, contracted with $df$ using the logarithmic two-form, span
\[
 H^1\bigl(\PP^1,\omega_{\PP^1}(o)(-D_0)\bigr).
\]
For $e=1$ the $a$ direction alone spans it.
\end{lemma}
\begin{proof}
A contraction of a vertical vector field along $f$ vanishes on $D_0$ and has at most a simple pole at $o$.
Thus the indicated projection of the Kodaira--Spencer class is defined, and it vanishes for a direction along which the map lifts infinitesimally.
We compute it as a principal part.
Choose $z$ with its only pole at $o$, normalized by $u=y/x=z+O(1)$ there.
At the poles of $T$ above $P_*$ the function $F_0=T-u$ is regular.
At $o$,
\[
              F_0=-mz+d_*+O(z^{-1})
\]
for a constant $d_*$. Only these places at infinity enter this principal-part calculation. The function $u$ may also have poles over finite $T$.

Write $(A,S)=(\dot a,\dot s)$ and choose a local lift of this vector along the map.
On the affine surface let $\gamma=\dot x\,dy-\dot y\,dx$.
At a pole use coordinates $\zeta=1/u$, $w=T-cu$, with $c=1$ at $P_*$ and $c=1-m$ at $Q_*$.
Here $Tu^{-1}-c$ is the difference of the additive coordinate from $c$.
Dividing by the local normal parameter $u^{-1}$ gives $w$, so these are regular coordinates in the respective blowup charts.
At $o$ we may choose the lift after this auxiliary blowup, since $f$ meets $J$ simply.
Changing the lift on the original surface introduces at most a simple pole there.

With $u,T$ held fixed the branch $x=u^2+O(\zeta^2)$ satisfies
\[
 x^3-u^2x^2+(a+sT)x+bT=0.
\]
Implicit differentiation at $s=0$ gives $x x_T=-b\zeta^2+O(\zeta^6)$ and $x x_a=-1+O(\zeta^4)$. Since $y=ux$ we obtain
\[
 \gamma=x x_T(\dot T\,du-\dot u\,dT)+x x_a(A+ST)\,du .
\]
The first term is a unit times a contraction with $d\zeta\wedge dw$.
Hence \(\gamma+(A+ST)\,du\) is regular in these charts.
The pullbacks of the regular target differentials and the contractions occurring here vanish on \(D_0\), since \(D_0\le R\).

To cancel the polar part due to the slope use the affine polynomial forms
\[
 K=\frac{x(2x\,dy-3y\,dx)+(4a_0/3)\,dy}{b},
 \qquad \theta=\frac{T\,dT-K+dx/2}{7}.
\]
On the central surface,
\[
 x(2x\,dy-3y\,dx)=-(2a_0x+3bT)\frac{dx}{u}
                          +\frac{b x}{u}\,dT .
\]
Substituting $x=u^2+O(\zeta^2)$ and $y=u^3+O(\zeta)$ gives $K\equiv u\,dT-6T\,du$ modulo regular target forms in the blowup chart.
Indeed $u\,d(x-u^2)$, $(x-u^2)du$ and $(x/u-u)dT$ are regular there.
Together with $dx/2\equiv u\,du$, this gives
\[
 \gamma+A\,dT+S\theta
       \equiv A\,dF_0+\tfrac S7 F_0\,dF_0 .
\]
The omitted contractions and regular target forms vanish on $D_0$. The right side is regular above $P_*$. At $o$ its terms with pole order at least two are
\begin{equation}\label{eq:jet}
 p_{A,S}(z)\,dz=\left[-mA+\tfrac S7(m^2z-md_*)\right]dz .
\end{equation}
There is no residue from $F_0\,dF_0$, which is exact.

The forms $\gamma+A\,dT+S\theta-p_{A,S}(z)\,dz$ on the local charts are sections of $\omega(o)$ and restrict to $-p_{A,S}(z)\,dz$ on $D_0$.
The differences of the forms on overlaps are the contractions of the vertical differences of the chosen lifts.
Hence the projected class is, up to a common sign, the connecting image of $p_{A,S}(z)\,dz|_{D_0}$ under
\[
 0\longrightarrow\omega(o)(-D_0)\longrightarrow\omega(o)
            \longrightarrow\omega(o)|_{D_0}\longrightarrow0 .
\]
Since $\omega(o)\simeq\cO(-1)$ has zero cohomology, this connecting map is an isomorphism.
The coefficient of $A$ in \eqref{eq:jet} is a nonzero constant and that of $S$ is affine with nonzero slope.
They interpolate on two distinct points and on a first-order neighborhood of one point.
This proves the lemma, including the case $D_0=2q$.
\end{proof}

\subsection{Passing through an intersection of stationary components}
Write $S$ for the local parameter space of \eqref{eq:localfamily}, with coordinates $(c_0,\ldots,c_{m-1},a,d,\epsilon)$.
The $c_j$ vary a divisor on a fixed surface.
The projection \(\pi:S\to B\) forgets the coefficients and retains the surface parameters \((a,d,\epsilon)\).
The desired divisors have total genus defect $m$ on the lift.

Take a smooth semiuniversal equation base for each singularity of $C$, allowing the singular point to move, and let $V$ be their product.
The equations in the chosen balls give a map $\Phi:S\to V$.
Let $\widehat\Delta$ be the product of the normalizations of the local equigeneric loci.
By the parametrization theorem used in Lemma~\ref{eqgen-imm}, it is smooth of dimension $\dim V-m$, carries a simultaneous normalization, and has a single point over the central equation \cite[Thm.~II.2.59]{gls}.
Its map to $V$ is finite onto its image.
The chosen equation family over $V$ is versal at the nearby multigerms, up to redundant smooth parameters, by openness of versality.
Form the right-hand fiber square
\begin{equation}\label{eq:pullback}
\begin{tikzcd}[row sep=1.3em,column sep=3.0em]
 & Z\arrow[r]\arrow[d] & \widehat\Delta\arrow[d] \\
 B & S\arrow[l,"\pi"']\arrow[r,"\Phi"'] & V .
\end{tikzcd}
\end{equation}
The covering map is the composite \(Z\to S\to B\). Its local geometry depends on the differential of \(\Phi\) in the surface directions.

\begin{proposition}\label{normal}
At the point of \eqref{eq:pullback} corresponding to $C$, the germ $Z$ is normal and the map $Z\to B$ is finite and flat. All the stationary branches through $C$ can be joined by continuation over the regular part with $\epsilon\ne0$.
\end{proposition}
\begin{proof}
In the fiber over \((a_0,d_0,0)\) the coefficients $c_j$ parametrize a neighborhood of $C$ in the monic linear system on the stationary surface.
Integrality is open there.
A nearby integral member with total $\delta=m$ in the balls is rational, and Proposition~\ref{spectral} and Lemma~\ref{finite-stat} give only finitely many such curves at fixed $a_0$.
The map \(\widehat\Delta\to V\) has finite fibers, so the point of \(Z\) is isolated over \((a_0,d_0,0)\).
The analytic finiteness theorem gives a finite representative over \(B\).
The fiber product has $\dim V$ equations in a smooth space of dimension $\dim V+3$.
Finiteness bounds its dimension above by three, so it is a local complete intersection of pure dimension three.
It is Cohen--Macaulay and finite flat over the smooth three-dimensional base.

Consider a point of $Z$, write $\nu$ for the simultaneous normalization in the balls, and set $\rho=\deg R$ for the ramification divisor of the parametrizations. For $D_0\le R$ of length $e$ consider the quotient
\begin{equation}\label{eq:Q}
 Q_{D_0}=\bigoplus_{\text{balls}}
   H^0\!\left(\omega_{C_{\rm loc}}/
          \nu_*\omega_{\widetilde C_{\rm loc}}(-D_0)\right).
\end{equation}
It has dimension $m+e$. The quotient for $D_0=0$ has length $\delta$ at a singularity by duality for the normalization. The further quotient on the smooth source has length $e$.

Over the incidence of normalized curves with such divisors, the spaces \(Q_{D_0}\) form a vector bundle.
To see this, note that the finite relative normalization has smooth relative source.
Its dualizing trace is the inclusion above and commutes with base change (locally one can take both duals over a smooth finite projection of the curve to a disc).
Both the relative dualizing sheaf and the direct image of the relative source dualizing sheaf twisted by the universal divisor are flat over the base.
Fiberwise injectivity and the local criterion of flatness give a flat quotient with finite support.

After shrinking, the zeros of $d\nu$ lie in the interiors of the balls and form a closed finite family. Its relative Hilbert schemes of lengths one and two are proper, so the two incidences are proper over $Z$.

For a local equation $F$ in coordinates with relative two-form $h\,dx\wedge dy$, a variation $G$ gives the element $hG\,dx/F_y$ of \eqref{eq:Q}, interpreted as a dualizing differential.
Use a form nonvanishing on the balls, specializing to the logarithmic form of the stationary surface.
Changing the coordinate lift adds a contraction with $d\nu$, which vanishes on $D_0$.
Multiplying the equation by a unit leaves the quotient differential unchanged.
Thus the variations in $c,a,d$ give holomorphic columns in these vector bundles.
By \eqref{eq:localfamily} the $d$ column divided by $\epsilon^2$ has a holomorphic extension.

Let $\kappa:\widehat\Delta\to V$ be the parametrization map. For $D_0=R$ the vanishing of the column is precisely the condition for an equation variation to lie in $\operatorname{im}d\kappa$. On each branch the required equation is
\[
 G\circ\nu=-(F_x\circ\nu)\dot x-(F_y\circ\nu)\dot y .
\]
Multiplying by the residue generator identifies $(F_x,F_y)\cO_{\widetilde C}$ with the differentials generated by $d(x\circ\nu),d(y\circ\nu)$, namely $\omega_{\widetilde C}(-R)$.
The map from the versal equation tangent space to $Q_R$ is onto because the residue generates the local dualizing module and $F,F_x,F_y$ map to zero in this quotient.
It follows that \(\operatorname{im}d\kappa=\ker(TV\to Q_R)\) has codimension \(m+\rho\).
Since \(\dim\widehat\Delta=\dim V-m\), we have \(\dim\ker d\kappa=\rho\).
Taking tangents in the fiber square \eqref{eq:pullback} gives
\begin{equation}\label{eq:tangent-pullback}
 0\longrightarrow\ker d\kappa\longrightarrow TZ\longrightarrow
 \ker\bigl(TS\xrightarrow{\,d\Phi\,}TV\longrightarrow Q_R\bigr)
 \longrightarrow0 .
\end{equation}
Indeed a tangent \(\xi\in TS\) lifts to the pullback exactly when \(d\Phi(\xi)=d\kappa(\widehat\xi)\) for some \(\widehat\xi\in T\widehat\Delta\). Two such lifts differ by an element of \(\ker d\kappa\).

At the central curve the \(m\) coefficient directions form \(H^0(N_C)=H^0(\omega_C(Q_*))\), by adjunction and \(H^1(\cO_Y)=0\). Evaluation in \(Q_{D_0}\) fits into the exact sequence
\begin{equation}\label{eq:coker}
 0\longrightarrow H^0(N_C)\longrightarrow Q_{D_0}
   \longrightarrow H^1\bigl(\PP^1,\omega_{\PP^1}(o-D_0)\bigr)
   \longrightarrow0 .
\end{equation}
To obtain it, include \(\nu_*(\omega_{\PP^1}(o-D_0))\) in \(\omega_C(Q_*)\). The quotient is supported in the chosen balls. The first sheaf has no global sections, and the second has zero \(H^1\) by duality.
The images of the \(a\) column and the extended \(\epsilon^{-2}\partial_d\) column in the last term of \eqref{eq:coker} are precisely the classes of Lemma~\ref{jets}.
To see the identification, continue the equation in local surface charts and take residues.
On overlaps the differences of the residue lifts are contractions of $d\nu$ with the differences of the target lifts.
This is the Kodaira--Spencer cocycle in \eqref{eq:coker}.
Any other continuation of the global equation changes the residue by a coefficient column.
At $\epsilon=0$ the divided $d$ column agrees with the independent $s$ column by \eqref{eq:scaled}--\eqref{eq:localfamily}.

In $Q_0$ the coefficient columns have rank $m$.
For $e=1$ adjoining the $a$ column gives rank $m+1$.
For $e=2$ adjoining $a$ and the divided $d$ column gives rank $m+2$.
Properness of the divisor incidences makes these rank bounds hold on every sufficiently close fiber for every $D_0$ of the indicated length.

Suppose \(\epsilon\ne0\). If \(\rho\le1\), the columns surject onto \(Q_R\), and \eqref{eq:tangent-pullback} gives
\[
              \dim TZ=(m+3)-(m+\rho)+\rho=3 .
\]
Thus \(Z\) is smooth at this point.

If \(\rho\ge2\), choose \(D_0\le R\) of length two.
In \(Q_{D_0}\) divide out by the span of the \(m\) coefficient columns, writing \([a],[d],[\epsilon]\) for the images of the remaining directions.
The first two are independent at \(\epsilon\ne0\).
For a tangent vector to \(Z\) one has
\[
                   \dot a[a]+\dot d[d]=-\dot\epsilon[\epsilon].
\]
For each \(\dot\epsilon\) there is at most one pair \((\dot a,\dot d)\).
The differential of \(Z\to B\) has rank at most one here.
The locus in question is the image of the proper incidence of length-two subdivisors of \(R\).
On any of its reduced irreducible components a finite map in characteristic zero has generic differential rank equal to the dimension of that component.
Thus this locus off \(\epsilon=0\) has dimension at most one.

On $\epsilon=0$ the stationary branches occur with the free parameter $d$.
Each branch has an immersed general member.
Indeed over the function field of the branch normalize the integral rational curve and spread out its finite map from the smooth model.
After an étale localization in characteristic zero one can lift a nonzero tangent in the $a$ direction along this family.
At a ramification point the length-one assertion of Lemma~\ref{jets} would forbid such a lift.
The finite flat map $Z\to(a,d,\epsilon)$ has no divisorial component in $\epsilon=0$ lying over a proper analytic subset of the $(a,d)$-plane.
At the general points just considered $\rho=0$ and the coefficient columns already give smoothness.
Thus $Z$ is regular in codimension one.
The germ is Cohen--Macaulay, so Serre's criterion gives normality.
Its local ring is therefore a domain.

Each stationary branch gives a family of equations by Proposition~\ref{spectral}.
Along each branch the nearby integral curves have total $\delta=m$, all of it in the chosen balls by properness of the central curve and openness of smoothness off the balls.
Upper semicontinuity in the separate balls forces each local total to persist.
Finiteness and surjectivity of the normalized equigeneric map lift each such arc after finite base change, through its unique point above the central equation.
Distinct generic stationary points give distinct equations.
Take an irreducible finite representative of the normal germ \(Z\) and remove the inverse images of $\epsilon=0$ and of the branch locus.
This is a connected, and hence path-connected, complex manifold.
Indeed the smooth locus of an irreducible complex space is connected, and deleting a proper complex analytic subset from that locus preserves path connectedness.
Nearby general sheets belonging to all the incident branches are therefore joined over it.
Choosing their common base point gives the asserted permutations by based loops.
\end{proof}

\subsection{Identifying the multiplicities at the two fibers}
At a general finite $a$, the proof of Proposition~\ref{normal} gives $\rho=0$ and an isomorphism on tangent spaces for projection to $(a,d,\epsilon)$.
Each of the $p_2(m)$ stationary equations thus gives one cap sheet for small nonzero $\epsilon$.
Immersion persists in the balls, and the full arithmetic genus of the lift has already been accounted for there.
The outside diagrams are prescribed.
The number of these sheets is exactly the number of fillings at the two active positions.
For the size assertion of Theorem~\ref{two-positions}, we also need to know which fibers receive the boxes.

Write $r=t^{-2}$, $a=-3r^2$, $\gamma=\epsilon/t$, and fix $d=d_0$. After the dilation of Corollary~\ref{ends}, the original coordinates are
\[
 x=\gamma^2\bar X,\qquad y=\gamma^3\bar Y,\qquad v=\gamma^6\bar T .
\]
The new Weierstrass coefficients have leading terms $-3,b\bar T$.
The remaining terms are $d_0\gamma^2\bar T$, $A_i\gamma^{6i-4}\bar T^i$ and $B_i\gamma^{6i-6}\bar T^i$.
The marking has local parameter $t^5$ at the origin on the new infinity cubic.
Blowing up the moving smooth marking on these contracted Weierstrass models gives a single proper family over a bidisc in $(\gamma,t)$.
At $t=0$ the blowup restores the section.
At $(0,0)$ the finite rational fibers are $F_+$ and $F_-$ from Corollary~\ref{ends}.
The remaining singular fiber is the irreducible infinity cubic $F_\infty$ on the contracted Weierstrass model.

Every limiting rational image cycle of weight $M$ at this corner has the form
\[
 O+kF_++lF_-+iF_\infty,\qquad k+l+i=M .
\]
The generic elliptic fiber sees the degree-one bundle of the zero section, forcing $O$ as horizontal divisor.
Every vertical component of a rational limit is rational.
Properness of stable maps on the projective model and of the complete system (of dimension $M$ by restriction to the anticanonical divisor) applies also after contraction to the isolated Weierstrass singularity.
Exceptional components mapping to that point have zero pushforward cycle.
The finitely many displayed cycles have disjoint neighborhoods which contain every nearby enumerative sheet after shrinking the bidisc.

There are two specializations to this corner.
On the axis \(\gamma=0\), \(t\ne0\), the full-system limit is a spectral curve \(C_{\mathrm{st}}(t)\) plus \((M-m)J\).
An end of sizes \((k,m-k)\) approaches the cycle with coefficients \((k,m-k,M-m)\) by Corollary~\ref{ends}.

On \(t=0\), \(\gamma\ne0\), the cap is elliptic.
Write \(F_\nu(\gamma)\) for its twelve nodal fibers.
Two approach \(F_+\) and \(F_-\), and the other ten approach infinity.
Fix small \(t\ne0\) and take \(\gamma\) sufficiently close to zero to identify the stationary sheets.
Continue a nearby general sheet towards the split elliptic axis inside the bidisc.
Properness confines it throughout to the neighborhood of one corner cycle.
Along this path the original cap has \(A(0)=-3\gamma^4\) and marking parameter \((\gamma t)^5\), so the tube distinguishing the ten exterior diagrams is still defined.
Paths may avoid the proper exceptional loci, after a small displacement of the free coefficients if required.
The common cycle at the corner gives the comparison

\begin{equation}\label{eq:specializations}
\begin{tikzcd}[row sep=1.8em,column sep=2.0em]
 C_{\gamma,t}\arrow[r,"t\to0"]\arrow[d,"\gamma\to0"'] &
 O+\sum_\nu |\lambda_\nu|F_\nu(\gamma)\arrow[d,"\gamma\to0"] \\
 C_{\mathrm{st}}(t)+(M-m)J\arrow[r,"t\to0"'] &
 O+kF_++(m-k)F_-+(M-m)F_\infty .
\end{tikzcd}
\end{equation}
In particular the two elliptic multiplicities can be read off at the stationary end, simultaneously for every sheet over the chosen base point.

\subsection{Proof of Theorem~\ref{two-positions}}
The affine curve $Z_m$ of equilibria is connected by Theorem~\ref{rowres}.
Its finitely many irreducible components have connected intersection graph.
On the regular part of any one irreducible component, paths join all the sheets of that component.
Such compact paths lift to the actual cap family by the local étale charts at immersed spectral curves.
At any finite intersection Proposition~\ref{normal} joins the branches which meet there.
Thus all $p_2(m)$ sheets with the specified outside diagrams are in one orbit.
Only finitely many compact paths are needed.
They can be chosen with $a$ bounded, $d$ near $d_0$, and $\epsilon$ arbitrarily small in the original cap chart.

For the second assertion start with the row of Lemma~\ref{sepstat} at a large oriented stationary parameter.
For each other sheet take a distinguishing loop there.
These loops lie entirely in the regular part of the stationary cover after discarding finitely many additional exceptional values.
Displacing them to the cap family preserves transport on the regular sheets.
Square~\eqref{eq:specializations} identifies the ordered sizes before and after each loop with the corresponding elliptic multiplicities.
The size comparison therefore distinguishes the chosen filling on the cap.

We transport these paths to a common K3 fiber.
On the moving cap the ten outside diagrams are fixed on every sheet, even if its weight on the chosen pair differs from $m$.
A genus-zero source lifts to the tube cover.
To fix the translate, take the lift meeting the copy of a small disc in \(J\) determined by \(\widetilde O\) on the elliptic limit.
The curve meets \(J\) once, and its point of intersection remains in this disc on the chosen cap chart.
The compact class of the lift therefore continues with the same coefficients on the ten exterior chains.

For the opposite cap choose a general rational elliptic surface with the same smooth $J$.
Move its last blowup point so that its normal class is $-\eta$ when that on the moving cap is $\eta$.
This depends holomorphically on the small disc of markings.
Translate the gluing as in Section~\ref{sec:elliptic} to match the degree-$g$ class for every splitting of the weight.
On the opposite cap Lemma~\ref{lifted} gives one deformation over the entire disc for each tuple of twelve diagrams, so all twelve positions are fixed.
The count on the two caps exhausts the K3 cover.

At regular parameters the local equigeneric sheets extend across a small nonzero smoothing.
Choose a nowhere-zero normal smoothing along the circle (its complex line bundle over the circle is trivial) and displace the loop slightly.
The étale sheets then have the same permutation.
The elliptic comparison of Section~\ref{sub:moving} identifies the labels and transports the construction to any chosen pair.

Weight zero has one filling.
For weight one it suffices to exchange the two nodal fibers in the cusp neighborhood.
Write $\lambda=A(0)$ in the original elliptic equation, put $\lambda=w^2$, $v=w^3 u$, and divide the discriminant by $w^6$.
Near the cusp it is $4+27b^2u^2+O(w)$.
The two simple roots continue in $w$ and the leading terms in $v$ are opposite nonzero multiples of $w^3$.
A loop about $\lambda=0$ exchanges them.
The same tube and smoothing arguments fix every outside diagram, and the two possible fillings already have different sizes.
This completes the proof.

\section{Permutations of tuples of partitions}\label{sec:group}

Let \(G\) act on \(\Omega_{24}(g)\) with the two properties of Theorem~\ref{two-positions}.
As before, \(G_I\) is the subgroup whose elements fix every diagram outside \(I\).
When \(|I|\ge2\), there is a distinguished filling of \(I\) whose size vector can be separated from that of any other filling by some element of \(G_I\).
To obtain it, put all the available weight in a distinguished filling of a pair in \(I\).
If a second filling occupies a position of \(I\) outside that pair, the vectors already differ.
Otherwise Theorem~\ref{two-positions} separates them on the pair.

\subsection{Separating two fillings}
\begin{lemma}\label{pair-group}
Fix the diagrams outside a set $I$ of at least five positions. If the weight left on $I$ is positive, $G_I$ acts doubly transitively on its fillings.
\end{lemma}
\begin{proof}
We first note that the action is transitive for any $|I|\geq2$.
A move on two positions can put their combined weight at either one.
Repeating this operation concentrates a filling at a single position, where its shape can be prescribed using an empty second position.

For distinct fillings \(x,y\) of weight \(j\) define
\[
 D(x,y)=\sum_{i\in I}\max\{u_i(x)-u_i(y),0\}
       =j-\sum_{i\in I}\min\{u_i(x),u_i(y)\}.
\]
Thus \(D(x,y)=D(y,x)\), with value \(j\) precisely when the supports are disjoint.
Fix an orbit of ordered pairs and choose \((x,y)\) maximizing \(D\).
Its value is positive.
Otherwise transitivity would put the distinguished filling in the first entry of a pair whose two size vectors still agree after every move.

Divide \(I\) into \(I_+,I_-\) so that \(u_i(x)\ge u_i(y)\) on \(I_+\) and \(u_i(x)\le u_i(y)\) on \(I_-\), assigning ties arbitrarily.
The sums of the differences on these two sets are \(D\) and \(-D\).
A move within one set preserves its sum.
Reversal of any of its weak inequalities would make the sum of the positive parts exceed \(D\), contrary to maximality.
Concentrating \(x\) at one position of \(I_+\) therefore concentrates \(y\) there as well, if it has any weight on \(I_+\).
Concentrate \(y\) in the same way on \(I_-\).
We have reached a pair supported on two positions, one in each set.

Suppose $D<j$.
At one of the two occupied positions the heavier and lighter fillings, denoted there by $X$ and $Y$, have respective masses $u>v>0$.
Keep the opposite position fixed.
On all the remaining positions the inequality $u_i(X)\geq u_i(Y)$ persists under every move fixing that opposite position and supported on the others.
Indeed the total difference on the remaining positions is \(D\), so a reversed inequality would again increase \(D\).
Put exactly one box of $X$ at a reference position and the rest elsewhere.
Denote the light mass at the reference by $e\in\{0,1\}$.

We claim that, with the opposite and reference positions now held fixed, a position of heavy mass $w$ has light mass $ew$ in every configuration so obtained.
This is immediate for $w=0$.
For $w=1$, suppose the light indicators at this position and at the reference differ.
On these two positions the heavy filling has the five possibilities in Table~\ref{tab:five}, and the group acts transitively on them by Theorem~\ref{two-positions}.
Let \(K\) be the kernel of its action on the two light fillings.
The index of \(K\) is at most two.
Its orbits on the five heavy fillings have the same size by normality, and the quotient group permutes these orbits transitively.
Their number thus divides both five and the index, so \(K\) is transitive on the heavy fillings.
One can move both heavy boxes to the position empty of light boxes while fixing the light filling.
This violates the inequality above.

For $w\geq2$, keep the position in question fixed as well and concentrate the remaining heavy mass on at most one other position.
There are at least two positions available for this operation, so a common vacancy remains.
Split the $w$ boxes between their original position and this vacancy with both new masses positive.
The assertion for smaller masses applies to both positions, and their joint light mass was preserved.
Induction proves the claim.
Including the reference and summing gives $v=eu$, contrary to $0<v<u$.

Hence $D=j$.
The supports of the two fillings at a maximizing pair are disjoint.
Concentrate each filling at one position using moves disjoint from the other filling.
A move on this position and a vacancy can prescribe both the shape and the location of the concentrated filling while fixing the other one.
A third, vacant position allows the occupied positions to be interchanged if necessary.
Every orbit therefore contains the same ordered pair of single rows on two prescribed positions.
\end{proof}

\subsection{The alternating subgroup}
For a primitive group on a finite set, the nonempty fibers of an equivariant map form an invariant partition. If there are fewer possible values than elements in the set, the map must therefore be constant.

\begin{proposition}\label{group-large}
A group $G$ satisfying the two conclusions of Theorem~\ref{two-positions} contains $\Alt_{N_g}$ for $g\geq2$.
\end{proposition}
\begin{proof}
Let $\mathcal A$ and $\mathcal B$ consist of the fillings supported on the first and last twelve positions, respectively.
Each set has cardinality $M=p_{12}(g)$.
The subgroup $H$ supported on the first twelve fixes $\mathcal B$ pointwise and acts primitively on $\mathcal A$ by Lemma~\ref{pair-group}.
Its image on $\mathcal A$ is nonsolvable.
To see this, reserve the seventh position for $g-1$ boxes of prescribed shape, and put the remaining box at one of the first six.
For each pair of the six positions, an element supported on that pair exchanges the two corresponding fillings and fixes the other four.
The group generated by these elements preserves this set of six and acts on it as $\Sym_6$.

Put $n=p_{24}(g)$ and $c_i=p_{12}(i)$.
Adjoining a part of size one in a fixed color shows that $c_i$ is nondecreasing.
For each $0\le i\le g/2$, adjoin to a filling of size $i$ one part of size $g-i$, in any of twelve colors.
An output has at most two parts of size at least $g/2$, so it has at most two preimages in this count.
Consequently
\begin{equation}\label{eq:size}
 M\ge 6\sum_{i\leq g/2}c_i,\qquad
 324\le n=\sum_{i=0}^g c_i c_{g-i}
             \le 2M\sum_{i\leq g/2}c_i\le M^2/3 .
\end{equation}

The subgroup \(H\) fixes \(M\) points and acts primitively with nonsolvable image on \(M\) other points.
By \eqref{eq:size} we have \(M^2\ge3n\).
We use the classification of finite doubly transitive permutation groups \cite[\S4.8 and Tables~7.3--7.4]{cameron}.
Double transitivity here follows from Lemma~\ref{pair-group} with $|I|=24$.
In degree greater than $276$ the possibilities, apart from groups containing the alternating group, are affine groups, the projective point or dual point actions, the unitary, Suzuki and Ree actions of rank one, and the actions of $\mathrm{Sp}_{2d}(2)$ on quadratic refinements of specified type.

Suppose first that the letters lie in an affine space $V$ with $|V|<M^2$ and that the action extends to affine transformations of $V$.
Choose the origin in $\mathcal B$.
Then $H$ fixes the linear span $W$ of $\mathcal B$ pointwise.
Since $|W|\ge M$, there are fewer than $M$ cosets of $W$.
The fibers of $\mathcal A\to V/W$ form an invariant partition.
Primitivity puts all of $\mathcal A$ in one coset, on which $H$ acts by translations.
This contradicts nonsolvability.
The argument applies to the affine case with $|V|=n$ and also to the symplectic case.
All quadratic refinements of a fixed symplectic form on $\mathbb F_2^{2d}$ form an affine space of cardinality $2^{2d}$.
Each of the two degrees is $2^{d-1}(2^d\pm1)$, so the ambient cardinality is at most $8n/3<M^2$ for $d\geq2$.

Consider next a projective point action on \(\PP(V)\) over \(\mathbb F_q\).
Let $d=\dim V$ and let $W$ be the $w$-dimensional span of the lines in $\mathcal B$.
Write $L_j=(q^j-1)/(q-1)$.
Projection to $\PP(V/W)$, assigning one extra symbol to the lines in $W$, is $H$-equivariant.
If $w<d$, then $M\le L_w$ and $L_w L_{d-w}<L_d=n$.
Thus this projection has at most $1+n/M<M$ possible values.
For \(w=d\) there is only one value.

By primitivity either all of $\mathcal A$ lies in $W$ projectively or all lies over one line of $V/W$.
The projectively linear part of $H$ has cyclic quotient in $H$ and fixes a basis of lines for $W$ chosen in $\mathcal B$.
Its lifts act diagonally on $W$.
In the second case they act by upper triangular matrices on the inverse image of that one line.
Either case gives a solvable image on $\mathcal A$.
The same proof applies to the dual action.

Finally the two-point stabilizers in the unitary, Suzuki and Ree actions are solvable, also after the allowed outer automorphisms.
For the unitary action, two distinct isotropic lines span a nondegenerate plane, and their pointwise stabilizer is diagonal in an adapted basis, up to field automorphisms.
In the Suzuki and Ree actions the two-point stabilizer in the simple group is a cyclic torus of order $q-1$, extended at most by field automorphisms.
The subgroup $H$ fixes two points in $\mathcal B$ and has nonsolvable image on $\mathcal A$.
This excludes the remaining cases.
\end{proof}

\section{The sign of a real degeneration}\label{sec:real}

\begin{theorem}\label{odd}
For every $g\ge3$ the action of $G_g$ on the whole enumerative fiber contains an odd permutation.
\end{theorem}

By Proposition~\ref{group-large} it remains to find one odd permutation. A count of real points measures its sign even if several sheets ramify over the same surface.

\subsection{Conjugate paths and real nodes}
\begin{lemma}\label{conjpaths}
Let a finite étale cover of degree $N$ be defined over $\RR$, and let $u_-,u_+$ be two real points joined by a complex path in its base.
If $r_-,r_+$ sheets are real at its endpoints, going out along that path and back along the reverse of its conjugate gives a permutation of sign $(-1)^{(r_+-r_-)/2}$.
\end{lemma}
\begin{proof}
Write $T$ for transport along the path and $c_-,c_+$ for conjugation on its endpoint fibers.
Transport along the conjugate path is $c_+Tc_-$, so the loop acts by $c_-T^{-1}c_+T$.
Each $c_\pm$ has $(N-r_\pm)/2$ two-cycles.
Multiplying their signs gives the formula, since $N-r_+$ is even.
\end{proof}

Return to the ordinary cusp discriminant of Figure~\ref{fig:realcusp}.
The singular curves $Y^2=X^3+\alpha X+\beta$ have equation $Y^2=(X-t)^2(X+2t)$ at $(\alpha,\beta)=(-3t^2,2t^3)$.
The projection $t\mapsto\alpha$ of the normalized discriminant is a simple fold.
For $\alpha<0$ its two real points give two different curves.
At $t>0$ the two branches of the node are real.
At $t<0$ they are conjugate and the real point is isolated.
Such a node is called solitary.
A real nodal curve with $e$ solitary nodes has Welschinger sign $(-1)^e$.

In the K3 family the fold describes the curves near one chosen rational member.
To apply Lemma~\ref{conjpaths} one must count all the other curves as well.
The following criterion uses only the immersion of their real branches.
By a real branch we mean a branch fixed by conjugation, equivalently one whose preimage on the normalization is real.

\begin{lemma}\label{parity}
Let a real smooth primitively polarized K3 surface with $\Pic(X)=\ZZ H$ lie on a simple real fold of the rational-curve incidence.
Suppose at one real rational curve the whole local cover consists of the two fold sheets, and that crossing the fold creates two real nodal curves with opposite Welschinger signs.
If on every other real rational member of $|H|$ each conjugation-invariant branch is immersed, then $G_g$ contains an odd permutation.
\end{lemma}
\begin{proof}
Choose nearby generic real polarized surfaces $X_-,X_+$ on opposite sides, both of Picard rank one.
Write $r_-,r_+$ for their numbers of real rational curves.
Let $w_-,w_+$ be the signed counts with sign $(-1)^{e(C)}$, where $e(C)$ counts solitary real nodes.
The real Yau--Zaslow theorem gives $w_-=w_+$ since the real surfaces are deformation equivalent \cite[Thms.~A, B]{kr}.

At the central surface each effective divisor of class $H$ is integral by primitivity and Picard rank one.
There are only finitely many rational ones.
Indeed the maps of class $H$ form a space of finite type.
A curve parametrizing distinct rational images would, after finite base change and resolution of the total space, give a dominant generically finite map from a ruled surface to $X$.
Pullback would take the nonzero holomorphic two-form on $X$ to a nonzero holomorphic two-form on that ruled surface, which is impossible.
Each rational divisor has just its normalization as a stable map in that class.
The single nonconstant component maps with degree one.
A tree of contracted components attached to it would have an unstable leaf.

Properness separates the nearby sheets into sets according to their central limit.
Their individual complex cardinalities are constant on the connected enumerative open of a sufficiently small complex ball.
A set specializing to a nonreal curve has no real members.

Fix a set \(B\) specializing to a real curve other than the distinguished one.
Its real nodal members have a common sign, as we now verify.
Choose disjoint small neighborhoods of the singularities, conjugation invariant as a collection.
In a converging family of normalization maps the central source is smooth, so the preimages of the branches have disjoint moving discs.
Each conjugation-invariant disc is embedded on a smaller neighborhood because its central branch is immersed.

A solitary node can occur only at the intersection of two distinct conjugate discs.
Their central branches may be singular.
The number of intersections of these two discs, with multiplicity, is conserved, being the local multiplicity of the isolated zero of the difference of the parametrizations on the product of the two discs.
On a generic nodal member the intersections are transverse, and the nonreal ones occur in conjugate pairs.
Thus the number of solitary nodes from this pair of discs has constant parity.
No solitary nodes can approach a smooth real point of the limiting curve.
Summing gives the claim, also when the real normalization has no real points.

Write \(r_B^\pm\) and \(w_B^\pm\) for the unsigned and signed real counts in \(B\) on the two sides. If \(n_B\) is its complex cardinality and \(\sigma_B\) the common sign just computed, then
\[
 r_B^+\equiv r_B^-\equiv n_B\pmod2,\qquad
           w_B^\pm=\sigma_B r_B^\pm .
\]
Writing \(\Delta\) for the difference between the two sides gives
\[
          \Delta r_B-\Delta w_B=(1-\sigma_B)\Delta r_B
                                \equiv0\pmod4 .
\]
A set with nonreal limit contributes zero to both real counts.
At the distinguished fold the unsigned count changes by two and the two new real curves have opposite signs, so its contribution is \(2\bmod4\).
Summing and using \(\Delta w=0\) gives \(r_+-r_-\equiv2\pmod4\).

Join $X_-$ to $X_+$ in the complex enumerative open of the ball. Lemma~\ref{conjpaths} gives sign $-1$ for the resulting loop.
\end{proof}

\subsection{The two polarizations on a rational elliptic surface}\label{sub:sections}
The two components of the central surface will be conjugate.
On each we choose the same numerical class $L=A+B$, where $A$ is a section and $A\cdot B=s$.
The polarization $H$ on the smoothing has $H^2=2L^2$, so $g=L^2+1$.
If $B$ is another section, then $A^2=B^2=-1$ and this genus is odd.
Taking $B$ to be a smooth member of a conic pencil instead gives $B^2=0$ and increases the genus by one.
By a conic pencil we mean a pencil with smooth rational general member of anticanonical degree two.
Table~\ref{tab:real-caps} records the consequences at the double curve $J$.

\begin{table}[htbp]
\caption{The distinguished divisor on the two conjugate components.
Here $q$ is the common point of $A$, $B$ and $J$.
The drawings show local coordinates on one cap, with \(J\) dashed.
The last two rows give genus defects on the whole nearby curve.}\label{tab:real-caps}
\centering\small
\begin{tabular}{@{}lcc@{}}
\toprule
 & $g=2s-1$ & $g=2s$ \\
\midrule
Branches at \(q\) &
\begin{tikzpicture}[baseline=(current bounding box.center),x=.75cm,y=.63cm,font=\scriptsize]
 \draw[dashed] (0,-1.12)--(0,1.13) node[above] {$J$};
 \draw (-1.30,-.80)--(1.30,.80) node[right] {$A$};
 \draw (-1.30,.80)--(1.30,-.80) node[right] {$B$};
 \fill (0,0) circle[radius=1.3pt];
\end{tikzpicture} &
\begin{tikzpicture}[baseline=(current bounding box.center),x=.75cm,y=.63cm,font=\scriptsize]
 \draw[dashed] (0,-1.12)--(0,1.13) node[above] {$J$};
 \draw (-.75,0)--(1.45,0) node[right] {$A$};
 \draw[domain=-1.06:1.06,samples=65,variable=\z] plot ({.96*\z*\z},{\z});
 \node[right] at (1.04,1.00) {$B$};
 \fill (0,0) circle[radius=1.3pt];
\end{tikzpicture} \\[3pt]
Curve \(B\) & section & member of a conic pencil \\
Intersection divisor on $J$ & $2q$ & $3q$ \\
Class of degree zero on $J$ & $B-A$ & $2A-B$ \\
Genus defect away from $J$ & $2(s-1)$ & $2(s-1)$ \\
Genus defect required near $q$ & $1$ & $2$ \\
\bottomrule
\end{tabular}
\end{table}

In odd genus the cusp itself supplies the required local defect.
In even genus a second singularity must persist beside the cusp.
This accounts for the two levels in Section~\ref{sec:even} and for the double root that accompanies the triple root in Lemma~\ref{sextic}.
We first construct the divisor classes for arbitrary $s\ge2$.

Blow up the nine base points of a general pencil of plane cubics.
Its singular fibers are irreducible and nodal, by transversality to the cubic discriminant and avoidance of its codimension-two exceptional locus.
Put $F=3h-\sum e_i$ and $O=e_9$.
To identify the orthogonal complement of $O,F$ with the negative $E_8$ lattice, take the seven differences $e_i-e_{i+1}$, $1\le i\le7$, and $h-e_1-e_2-e_3$.
Their Gram matrix is the unimodular negative $E_8$ matrix.
Write $\|w\|^2$ for the positive squared length of $w\in E_8$.

\begin{lemma}\label{sec-lattice}
The sections of the elliptic surface are indexed by $w\in E_8$. Their classes and intersection numbers are
\[
 S_w=O+w+\tfrac12\|w\|^2 F,\qquad
 S_uS_v=\tfrac12\|u-v\|^2-1.
\]
\end{lemma}
\begin{proof}
The displayed class $S_w$ has square $-1$ and fiber degree one.
Riemann--Roch makes it effective since $K-S_w$ has negative fiber degree.
Its horizontal component is a section, which has square $-1$ by adjunction.
All remaining components would be whole fibers, so comparison of squares excludes them.
The negative square gives uniqueness.
Conversely the degree and square of a section put its class in the displayed form.
The formula for $S_uS_v$ follows by intersecting the two classes.
Here $F^\perp/\ZZ F$ identifies with the same $E_8$ lattice.
\end{proof}

We need primitive vectors of a prescribed squared length and one congruence modulo two. In the Euclidean realization of $E_8$, with unit vectors now denoted $e'_i$, choose the orthogonal roots
\[
 e'_5-e'_6,\quad e'_1+e'_2,\ e'_1-e'_2,\ e'_3+e'_4,\ e'_3-e'_4 .
\]
Write $k$ as a sum of four squares.
Add the first root to the combination of the last four with these four integer coefficients.
The resulting vector has squared length $2(k+1)$ and pairs to $-1$ with $e'_6-e'_7$, so it is primitive.
When its squared length is $4(s+1)$, exactly four coordinates of this vector $v$ are odd, since their number is divisible by four and lies between two and six.
Choose $w$ with entries $\pm1$ in these four positions, zero elsewhere.
One may change one sign to make $\sum_i(v_i-w_i)$ divisible by four.
Then $\|w\|^2=4$ and $(v-w)/2$ is in the even-sum integral sublattice of $E_8$.

\begin{lemma}\label{sec-meet}
Let $w\in E_8$ be primitive with $k=\|w\|^2/2-1>0$.
On a general marked cubic pencil the sections $O,S_w$ meet transversely at $k$ points, all on smooth fibers.
For a general real marked fiber $J$ with connected real locus one can choose a real pencil with one such coincidence on $J$.
At a very general such configuration the kernel of restriction on $F^\perp/\ZZ F$ is $\ZZ w$.
\end{lemma}
\begin{proof}
Mark a smooth fiber $J$ with its ninth point as origin, and denote the other points by $p_1,\ldots,p_8$.
Write $\ell=\cO_J(h)(-3[0])$.
The relation cutting out cubic pencils on this fixed curve is $3\ell=\sum_{i=1}^8 p_i$.
Indeed restriction of plane cubics to $J$ is surjective, with kernel its equation, and the restrictions through the nine distinct points form one line exactly under this relation.
The relation is primitive, so the parameter torus is $J^8$, away from the closed bad configurations.
Evaluation of a class $a h-\sum m_i e_i$ of $J$-degree zero is $a\ell-\sum_{i=1}^8m_ip_i$.
Its coefficient lattice modulo the one relation is $F^\perp/\ZZ F$, since the degree equation determines $m_9$.
Evaluation of a primitive $w$ is thus projection onto one $J$ in suitable integral coordinates.
Its kernel is $J^7$.

To count pencils with a coincidence on a singular fiber, fix the ambient plane.
The pencil space $\operatorname{Gr}(2,10)$ has dimension $16$.
A nodal cubic varies in dimension eight, and on it the nine ordered smooth base points vary in dimension eight subject to the complete-intersection relation.
Coincidence imposes one more condition.
In additive coordinates on the Lie algebra of the generalized Jacobian its differential on $\sum dp_i=0$ is $-\sum m_i\,dp_i$, nonzero unless all $m_i$ are equal, which would give $w=0$ modulo $F$.
Thus the pencils with such a coincidence have dimension at most fifteen.

Over smooth fibers the collision scheme is the zero scheme of the section difference.
It is open in the smooth kernel family over the elliptic modulus (one may impose a level structure).
It dominates the pencil space since the intersection number is $k>0$ and the general pencil avoids collisions over singular fibers.
Its projection is generically finite, so generic smoothness makes all these intersections simple on a general pencil.
Hence this open condition occurs over a general smooth modulus as well.

For a general real elliptic curve $J$ with connected real locus, the real points of $J^7$ and $J^8$ are Zariski dense.
We may therefore impose a transverse coincidence on the marked real fiber.
At a very general point of a primitive evaluation kernel, no independent lattice class evaluates to zero, since any independent evaluation still varies on its seven free elliptic coordinates.
\end{proof}

\subsection{Matching the real caps}\label{sub:realmatch}
We shall use conjugate caps $Y_1,Y_2$ along a common $J$, with polarization $L_i=A_i+B_i$ on each cap.
For odd genus their $J$-degree is $d=2$ and $D_i=B_i-A_i$.
For even genus $d=3$ and $D_i=2A_i-B_i$.
In each case $D_i$ has degree zero and primitive nonzero image in $J^\perp/\ZZ J$, and the construction starts on the smooth locus of the coincidence $D_i|_J=0$.
We vary these data on the two components before smoothing their union.

Starting from two identical real elliptic caps, let their nine marked points move on $J$.
Impose $D_i|_J=0$, matching of the two polarizations, and $N_{J/Y_1}\otimes N_{J/Y_2}\simeq\cO_J$.
On one cap the differential of a degree-zero restriction is $-\sum m_j\,dp_j$.
The coefficient vector determines its rational class, since $3a=\sum m_j$.
The equations for $J$ and for $D_i$ are independent because $D_i$ is nonzero modulo $J$.
Thus each projection to an individual coincidence cap is dominant after matching the normals.
The translation used to identify $J$ matches the polarizations, its differential being multiplication by $d$.
Near the identical pair choose the local translation which matches the coincidence points.
On releasing the coincidence equations, the two values $D_i|_J$ vary independently on the matched boundary.

If a projective initial union is used, choose additionally the same ample integral class $T$ in both markings, with $dT-(TJ)L$ independent of $J,D$ in $J^\perp$.
Such classes exist by openness of the ample cone.
After the polarized translation, matching $T$ imposes one further independent elliptic equation, as seen by evaluating this degree-zero class, up to multiplication by $d$.
Each projection still dominates its coincidence cap by independence of the three evaluations on the opposite cap.
The subsequent polarized deformation retains only $H$.

Conjugation interchanging the two surfaces is a real structure on this configuration germ.
Its fixed locus through the identical pair is maximal totally real in the smooth germ, hence misses a countable union of proper complex analytic subvarieties at very general points.
A degree-zero evaluation vanishing identically on the coincidence locus of one cap has coefficient vector rationally proportional to that of $D_i$.
Primitivity gives, on both caps at such a real pair,
\begin{equation}\label{eq:kernel}
        \ker(J^\perp\longrightarrow\Pic^0(J))=\ZZ D_i .
\end{equation}
In particular the normals have infinite order.
The real locus of the union lies on $J$.
Near a real point of the double curve we choose conjugate normal coordinates with $xy=t$ and $y=\bar x$ on the real locus.
The sign of the real smoothing parameter which admits real points is constant along the connected $J(\RR)$, since a nowhere-zero real trivialization of the product of the conjugate normal lines has constant sign.

\subsection{A genus bound on the smoothing annulus}
At a point of the double curve we use coordinates $xy=t$ normal to $J$ and $z$ along $J$.
If the limiting divisor cuts $J$ with multiplicity $d$ there, Weierstrass preparation gives a monic equation of degree $d$ in $z$.
Projection to the annulus $xy=t$ accounts at once for singular points of the nearby curve and for ramification at its smooth points.

\begin{lemma}[Discriminant on the annulus]\label{annulus}
Suppose the two central restrictions are reduced near the point in question.
On side $i$ let $\delta_i$ and $b_i$ be the local genus defect and the number of branches.
For a nearby reduced curve let $\delta_{\rm ann}$ be its total defect in the annulus and $R_{\rm ann}$ the total ramification of the normalized projection there.
Then
\begin{equation}\label{eq:annulus}
 2\delta_{\rm ann}+R_{\rm ann}
      =2\delta_1+2\delta_2+2d-b_1-b_2 .
\end{equation}
\end{lemma}
\begin{proof}
The order of the discriminant of the central equation on axis $i$ is $2\delta_i+d-b_i$.
Passing from the curve algebra to its normalization lowers that order by twice the colength $\delta_i$, by the trace-pairing formula for an index of lattices.
Each normalized branch of degree $e$ contributes $e-1$ in characteristic zero.
Conservation of the total order on the annulus follows by intersecting its discriminant with $xy=0$, or by the argument principle on its boundary circles.
Applying the same discriminant formula at the nearby points gives \eqref{eq:annulus}.
\end{proof}

Suppose both cap restrictions are integral rational curves of arithmetic genera \(a_1,a_2\), and all contact with \(J\) occurs at this point.
The arithmetic genus of the smoothing is \(g=a_1+a_2+d-1\), by the gluing sequence along the length-\(d\) intersection.
An integral rational member has total defect \(g\).
Away from the annulus upper semicontinuity bounds its defect by \(a_1+a_2-\delta_1-\delta_2\), so
\[
       \delta_{\rm ann}\ge d-1+\delta_1+\delta_2,\qquad
       0\le R_{\rm ann}\le 2-b_1-b_2
\]
by \eqref{eq:annulus}. Each \(b_i\) is at least one. Thus such a smoothing forces \(b_1=b_2=1\) and \(R_{\rm ann}=0\). An unramified projection on the normalization implies that every branch on the annulus is immersed.

\subsection{The Picard group along the fold}
The fold must meet the Picard-rank-one locus. We test a possible additional Hodge class at the Type II boundary, where its period is given by restriction to $J$.

Consider the matched components of Section~\ref{sub:realmatch}.
Assume that their smoothing class $H$ is primitive and has positive square.
Take the two independent boundary coordinates $D_i|_J$ (or local coordinates obtained from these by an invertible change) and write $w$ for all the remaining boundary parameters.
Suppose a family of simple folds is parametrized near the boundary by $(\epsilon,r,w)$, with $t=\epsilon^k$, $k\ge2$, and with the two remaining boundary coordinates equal to $\epsilon(U(r),V(r))+O(\epsilon^2)$ at the chosen value of $w$.
Allow $r$ to vary in a complex disc.

\begin{lemma}\label{rank}
If the vectors $(U(r),V(r))$ span $\CC^2$, a very general point of the punctured fold has Picard group $\ZZ H$. In a smooth real open of the fold there are such real points arbitrarily close to the prescribed real branch.
\end{lemma}
\begin{proof}
The tangents of the arcs span the tangent space of the polarized boundary.
Indeed the $w$ directions are free.
Projecting the tangents in $\epsilon$ to the other two boundary coordinates gives the assumed span.
Their normal component in $t$ is zero.

In the Type II period chart the rank-two isotropic monodromy lattice is $I$ in the primitive cohomology $H^\perp$.
Boundary coordinates are the elliptic modulus $\tau$ and seventeen elliptic periods $z$ for $I^\perp/I$ in $H^\perp$ \cite[Thm.~4.16 and \S\S7D--7E]{ae}.
At fixed modulus choose the ninth point as origin on each cap.
Its eight other points and its plane embedding bundle give nine coordinates.
Their evaluations on \(J^\perp\) are independent, since the coefficients \(a,m_1,\ldots,m_8\) of \(ah-\sum m_je_j\) determine \(m_9\) by the degree-zero equation.

In the full K3 lattice, \(I^\perp/I\) is represented over \(\mathbb Q\) by pairs of cap classes of equal \(J\)-degree, modulo \((J,-J)\). The degree-zero pairs give the subspace
\[
 \frac{(J^\perp_{Y_1}\oplus J^\perp_{Y_2})_{\mathbb Q}}
      {\mathbb Q(J,-J)},\qquad
 J^\perp_{Y_i}=\{D\in\Pic(Y_i):D\cdot J=0\},
\]
of dimension \(9+9-1=17\).
Orthogonal projection along \(H\) identifies it with the corresponding quotient for the primitive lattice.
Indeed it has codimension one in the full quotient and \(H\) has nonzero \(J\)-degree and positive square.
The period of a degree-zero pair is the difference of its restrictions.
Normal matching kills \((J,-J)\), and subtracting a multiple of \(H\) does not change the period differential on the polarized boundary.
The normal equation thus removes one of the eighteen evaluations on the two caps.
Matching \(H\) determines the relative translation, since its degree is nonzero.
We obtain seventeen independent periods at fixed modulus and the eighteenth boundary coordinate by varying \(\tau\).

If an additional flat Hodge class existed throughout an open of the punctured fold, continue it on the universal cover of the punctured parameter germ.
The lattice of classes everywhere of type $(1,1)$ is stable under the monodromy around $\epsilon=0$.
Its part orthogonal to $H$ is negative definite by the Hodge index theorem, hence has finite integral isometry group.
The unipotent local monodromy acts trivially there.
After subtracting a rational multiple of $H$ the additional class is thus a nonzero rational vector in $\ker N=I^\perp$, where $N$ is the logarithm of Type II monodromy.
Winding the original parameter $k$ times has the same kernel.

The period of an invariant class extends to the boundary. Its boundary equation in a local lift of the elliptic coordinates is
\[
       m+n\tau+(\xi,z)=0,\qquad \xi\in (I^\perp/I)_{\mathbb Q}.
\]
This follows by taking the periods on a basis of $I$ to be $1,\tau$.
For $\xi=0$ the equation cannot hold for a nonzero rational class since $\operatorname{Im}\tau>0$.
For $\xi\ne0$ it has nonzero boundary differential, whereas an extended equation vanishing on this fold kills all the boundary tangents exhibited above.
This excludes a persistent additional class.
Countability of the integral lattice gives the assertion, including on a smooth maximal totally real open by real analytic continuation and the Baire theorem.
At such a point the relative system makes $H$ effective.
Since $H$ has positive square and generates the Picard group, it is ample.
\end{proof}

\section{The real fold in odd genus}\label{sec:odd}

Let $g=2s-1$ with $s\ge2$.
The $2(s-1)$ nodes away from $J$ occur in conjugate pairs, so they will leave one unit of genus defect to impose at $q$ (Table~\ref{tab:real-caps}).
After they have been imposed, a curve is specified by a single level.
A double critical point of this level on the real smoothing circle will give the required cusp.

Take $A=O$ and $B=S_w$ for a primitive $w$ with $\|w\|^2=2(s+1)$.
By Lemma~\ref{sec-meet} we may choose real elliptic data for which $A,B$ meet transversely at $s$ points on smooth fibers, one on $J$ at a real point $q$.
The two sections persist uniquely as smooth \((-1)\)-curves under deformations of the nine blowups, since their normal bundles are \(\cO_{\PP^1}(-1)\).
Glue the conjugate caps as above, maintaining the coincidence on the two copies of $J$.
The degree-two bundles have the same double cut.
Near the identical pair equality of the doubled points gives equality of the points, both denoted $q$.
Write $L_i=A_i+B_i$ and $D_i=B_i-A_i$.
Then
\[
 L_i^2=2s-2,\qquad L_iD_i=0,\qquad D_i^2=-2(s+1).
\]
An irreducible rational curve disjoint from $J$ would have class a nonzero multiple of $D_i$ by \eqref{eq:kernel}. This is impossible by adjunction since $K_{Y_i}=-J$ and its square would be less than $-2$.

On the elliptic cap $L_i$ is nef, by intersection with its two named components and all other irreducible curves.
The nef divisor $L_i+J$ has positive square.
A curve orthogonal to it would lie in a fiber, and $L_i$ meets every irreducible fiber in degree two.
Hence $L_i+J$ is ample.
Ampleness persists nearby.
The class $H$ on a smoothing has square $4s-4$ and is primitive.
A parallel copy of $J$ pairs to two with $H$.
By unimodularity of $E_8$ some class in $J^\perp$ pairs to one with $D_i$ and therefore to an odd integer with $L_i=2A_i+D_i$.
The Thom exact sequence represents each two-cycle of intersection zero with $J$ by a compact cycle off $J$, which transports across the smoothing.

\subsection{Four critical points}
Write \(C_i=A_i+B_i\) on one cap, \(S=A_i\cap B_i\), and \(N_i=\cO_{C_i}(L_i)\).
The set \(S\) consists of \(s\) transverse intersections, including \(q\).
In the pair of caps the \(2(s-1)\) distant nodes occur in conjugate pairs.
Since \(H^1(\cO_{Y_i})=0\), the tangent space of \(|L_i|\) is \(H^0(N_i)\).
The smoothing parameter of a node is the value there of the equation variation.

Let \(j_A,j_B\) denote the inclusions of the two components in \(C_i\). Evaluation at the nodes fits into the sequence
\[
 0\longrightarrow
 j_{A*}\bigl(N_i|_{A_i}(-S)\bigr)\oplus
 j_{B*}\bigl(N_i|_{B_i}(-S)\bigr)
 \longrightarrow N_i\longrightarrow N_i|_S\longrightarrow0 .
\]
Indeed sections on the two branches glue when they have the same value at a node, and both values are zero in the kernel.
Each summand on its normalization line has degree \((s-1)-s=-1\), so evaluation \(H^0(N_i)\to H^0(N_i|_S)\) is an isomorphism.
Imposing only the \(s-1\) distant nodes leaves a line, on which evaluation at \(q\) is nonzero.
It varies the cut in \(|\cO_J(2q)|\).

The original section cuts out \(2q\) on \(J\).
Together with the variation nonzero at \(q\), its restriction spans \(H^0(\cO_J(2q))\).
Kodaira vanishing on the cap gives \(H^1(Y_i,L_i)=0\), since \(L_i=K_{Y_i}+(L_i+J)\).
The gluing sequence consequently gives \(H^1(X_0,H_0)=0\), and the two remaining lines of variations are identified by their restrictions to \(J\).
Base change and the implicit function theorem now leave one free linear-system parameter over the polarized base after the \(g-1\) distant nodes have been imposed.

Take this parameter as the level $v$. At $q$ the remaining equation can be solved for $v$, with a quadratic leading term in the seam coordinate. The parametric Morse lemma in that coordinate, chosen compatibly with conjugation, gives
\[
                   xy=t,\qquad v=z^2+\Phi(x,y,t,\ldots).
\]
The pure quadratic coefficients $\alpha,\beta$ on the axes are nonzero, since each cap restriction has an ordinary node there.
On the real locus $\beta=\bar\alpha$.
The linear coefficients $a,b$ on the axes are independent boundary parameters and $b=\bar a$.
Indeed the split member on each cap has two transverse branches over the normal coordinate.
Their seam values separate to first order by $D_i|_J$, so their intersection moves off $J$ to that same order.
At this intersection the derivative of the level along the axis, after the Morse coordinate has been eliminated, is zero, while its second derivative is nonzero.
The linear coefficient at the origin consequently varies simply with the corresponding difference.
The two differences are independent on the matched boundary by Section~\ref{sub:realmatch}.

Put $t=\epsilon^2$, $x=\epsilon r$, $y=\epsilon/r$ and $(a,b)=\epsilon(U,V)$. After subtracting the constant term and dividing by $\epsilon^2$, the level on the annulus converges with all derivatives to
\begin{equation}\label{eq:critical4}
       F(r)=\alpha r^2+\beta r^{-2}+Ur+Vr^{-1}.
\end{equation}
On $xy=0$ the critical equation $x\Phi_x-y\Phi_y$ has order two on each axis.
Its intersection with the central fiber therefore has length four.
This isolated complete intersection is finite flat in the parameters, giving four nearby critical points counted with multiplicity.
On the real circle $r=e^{i\theta}$, a rotation and a real change of scale put the limiting level in the form
\[
     f(\theta)=2\cos(2\theta)+u\cos\theta+v'\sin\theta .
\]
At $(u,v')=(-2\sqrt2,2\sqrt2)$, with $\varphi=\theta-\pi/4$, this is $4\sin\varphi(1-\cos\varphi)$.
Its derivative is $-4(2\cos\varphi+1)(\cos\varphi-1)$.
The critical point at $\varphi=0$ is double, with $f'''(0)=12$, and the other two critical points are simple with distinct nonzero values.
A variation of the first harmonic changes $f'(0)$ to first order.
The equations for a double critical point therefore define a simple real fold which persists for small positive $\epsilon$.
The distinguished level has an ordinary real cusp.
On the side with two real critical points their second derivatives have opposite signs.
In the equation $v=z^2+\Phi(\theta)$ this gives a crossing node on one level and a solitary node on the other.
The $g-1$ distant nodes contribute equally on both sheets.

It remains to choose a surface on this fold with Picard group $\ZZ H$. In \eqref{eq:critical4} the equations $r\partial_r F=(r\partial_r)^2F=0$ determine
\[
         U=-3\alpha r-\beta r^{-3},\qquad
         V=-\alpha r^3-3\beta r^{-1}.
\]
The determinant of the two derivatives with respect to \(U,V\) is \(2\), independent of \(r\).
The rescaled folds thus lift with the other boundary variables free by the implicit function theorem.
In any linear relation between these Laurent polynomials the terms in $r^3$ and $r^{-3}$ force both coefficients to vanish.
Lemma~\ref{rank} applies.

\subsection{The other real curves}
We verify the hypotheses of Lemma~\ref{parity} at a sufficiently close real Picard-rank-one point on the fold.
Otherwise take a contradicting sequence approaching the rescaled boundary point.
A real point supporting a singular real branch must limit to $J$, since conjugation exchanges the two caps.
Take a limit of the curves in the projective bundle of sections with central restrictions $L_i$.
At least one restriction is nonzero, and reality interchanges them, so both are nonzero.
It is a Cartier divisor and Lemma~\ref{compact} identifies it with a cycle of rational images.
No component maps nonconstantly to $J$.
Every component on a cap has positive $J$-degree by \eqref{eq:kernel} and adjunction.
The total $J$-degree there is two.
A double component would make $L_i=2A_i+D_i$ divisible by two, contrary to primitivity of $D_i$.
Consequently the restrictions are either both integral or both sums of two distinct rational curves.

At a simple seam point the divisor is a graph in the coordinate along $J$ on $xy=t$.
Thus a singular real branch approaching the double curve forces the seam cut to be $2p$ with $p$ real.
For two integral cap restrictions Lemma~\ref{annulus} and the genus bound following it exclude any singular branch near $p$.
If the restrictions split, both components $M,M'$ on cap $i$ have degree one and pass through $p$.
Their difference is in the kernel \eqref{eq:kernel}, so $M-M'=nD_i$ and $M+M'=L_i$.
The case $n=0$ is excluded by indivisibility.
Since $L_iD_i=0$, adjunction gives
\[
           p_a(M)=\frac{(s+1)(1-n^2)}{4}\ge0 .
\]
Hence $n=\pm1$. The two components are the unique negative representatives $A_i,B_i$, and $p=q$. The entire limit is $C_*$.

At $C_*$ the local equation can be written $z^2=\phi(x,y)$, $xy=t$, where the orders of $\phi$ on the central axes are both two.
There are four zeros on the nearby annulus counted with multiplicity.
At a zero of order $j$ the local equation is analytically $z^2=w^j$.
A singular branch requires an odd zero of order at least three, so the only possible multiplicities are $3,1$, contributing one to $\delta$.
The other $g-1$ units of $\delta$ must all come from the distant nodes by upper semicontinuity.
Hence the curve lies in the four-critical-point family already analyzed.
There is only one cuspidal level near this rescaled fold, as its other critical points have distinct simple levels.
Conversely, on the Picard-rank-one surface the distinguished member is integral and has $g$ units of $\delta$, so it is rational.

Upper semicontinuity in these disjoint neighborhoods forces the nearby rational curves through its local incidence to retain all the local contributions.
The fold supplies exactly two such sheets.
Lemma~\ref{parity} proves Theorem~\ref{odd} for odd $g$.

\section{The real fold in even genus}\label{sec:even}

Let $g=2s$ with $s\ge2$.
As Table~\ref{tab:real-caps} shows, the same $2(s-1)$ units of defect away from $J$ now leave two to be imposed near the triple cut.
We shall keep one ordinary node as the other singularity passes through a cusp.
The two conditions can be read on one polynomial.
Its double root locates the persistent node, and its triple root locates the cusp.

\subsection{A section and a conic pencil}
Take $A=O$ on a rational elliptic cap.
Choose $v,w\in E_8$ as in Section~\ref{sub:sections}, with $v$ primitive, $\|v\|^2=4(s+1)$, $w\equiv v\bmod 2E_8$, and $\|w\|^2=4$.
Put $u_\pm=(v\pm w)/2$ and $B=S_{u_+}+S_{u_-}$.
The two sections meet once by Lemma~\ref{sec-lattice}.
Their sum is nef of square zero.
Its restriction to their union is trivial, since it has multidegree zero on a rational tree.
The sequence \(0\to\cO_Y\to\cO_Y(B)\to\cO_B\to0\) and \(H^1(\cO_Y)=0\) give a second section nonvanishing on the tree.
These two sections span a base-point-free pencil, and $H^1(B)=H^2(B)=0$.
Restriction to a smooth elliptic fiber $J$ is an isomorphism on sections.
Indeed $(B-J)S_{u_\pm}=-1$, so an effective divisor of class $B-J$ would contain both sections and leave $-J$ effective.
The two spaces of sections both have dimension two.
The intersection numbers are
\[
 A^2=-1,\quad B^2=0,\quad AB=\|v\|^2/4-1=s,\quad AJ=1,\quad BJ=2 .
\]

The image of $D=2A-B$ in $J^\perp/\ZZ J$ is $-v$, hence primitive.
The class $L=A+B$ is nef on the elliptic cap because $B$ is nef and $LA=s-1\ge0$.
It has square $2s-1$.
As in odd genus, $L+J$ is ample, and remains so under small deformations.

Take the connected real elliptic seam and impose $D|_J=0$.
If $q=A\cap J$, the unique pencil member through $q$ cuts out $2q$ on $J$.
It is smooth at a very general coincidence.
Indeed the evaluation kernel in $J^\perp/\ZZ J$ on the elliptic cap is then $\ZZ v$.
A reducible pencil member cannot contain a fiber, since $BJ=2$ and $B$ has degree zero on every component of a pencil member.
Hence a reduced reducible member consists of two sections.

At the prescribed coincidence both sections would meet $J$ at $q$ and hence their section vectors would belong to $\ZZ v$.
Their difference would have squared length four by Lemma~\ref{sec-lattice}, since they intersect once.
This is impossible because $\|v\|^2=4(s+1)$.
A double section is excluded by primitivity of $v$.
An integral member has arithmetic genus zero and is smooth.
Denote the distinguished smooth member also by $B$.
It is tangent to $J$ at $q$ and crosses $A$ transversely there.
The \((-1)\)-curve deforms uniquely.
Base change and openness preserve generation of the pencil, and the distinguished member stays smooth near this point of the coincidence family.

Glue conjugate caps as in Section~\ref{sec:real}, now with $d=3$.
Equation~\eqref{eq:kernel} again excludes a rational irreducible curve disjoint from $J$, since $D^2=-4(s+1)$.
Write the common degree-three bundle as $\cO_J(3q_0)$ with $q_0$ chosen locally near $q$.
In additive coordinates $D_i|_J=3(p_{A_i}-q_0)$, so these two differences vary independently on the boundary.
The smoothing class $H$ pairs to three with a parallel copy of $J$.
A compact cycle on a cap pairing to one with $D_i$ pairs to a unit modulo three with $L_i=3A_i-D_i$.
Thus $H$ is primitive and $H^2=2L_i^2=4s-2$.

Put \(C_i=A_i+B_i\), \(N_i=\cO_{C_i}(L_i)\), and let \(S'\) be the part of \(A_i\cap B_i\) away from \(q\).
It has length \(s-1\).
At a contact of order \(j\), preparation gives a local double cover \(y^2=\psi(x)\), with central order \(2j\).
In a nearby fiber, a zero of order \(k\) contributes \(\lfloor k/2\rfloor\) to \(\delta\).
The defect stays \(j\) exactly when the degree-\(2j\) monic Weierstrass polynomial is a square.
The top \(j\) coefficients determine its monic square root successively.
This locus is smooth of codimension \(j\), and its tangent imposes vanishing on the length-\(j\) intersection.
In the central equation \(y(y-x^j)=0\) this is the conductor ideal \((y,x^j)\).

Let \(K\subset N_i\) be the kernel of evaluation on \(S'\). On the two normalization lines put
\[
 M_A=N_i|_{A_i}(-S')\simeq\cO_{\PP^1},\qquad
 M_B=N_i|_{B_i}(-S')\simeq\cO_{\PP^1}(1).
\]
Here the original degrees are \(s-1\) and \(s\). At \(q\) the two sections must still agree. With \(j_A,j_B\) denoting the inclusions in \(C_i\), this gives
\[
 0\longrightarrow K\longrightarrow j_{A*}M_A\oplus j_{B*}M_B
       \xrightarrow{\ \mathrm{ev}_{q,A}-\mathrm{ev}_{q,B}\ }
       N_i|_q\longrightarrow0 .
\]
The evaluations are onto on global sections, so \(h^0(K)=2\) and \(H^1(K)=0\). It follows that the \(s-1\) distant conditions are independent.

One direction in \(H^0(K)\) has nonzero value at \(q\).
A nonzero direction whose value there is zero vanishes identically on \(A_i\) and simply on \(B_i\).
The tangent to \(B_i\) at \(q\) is the tangent to \(J\), so this direction has nonzero first derivative along \(J\).
Together these give arbitrary constant and linear jets at \(q\).
The kernel of taking these jets on \(H^0(\cO_J(3q))\) is \(H^0(\cO_J(q))\), of dimension one, generated inside \(H^0(\cO_J(3q))\) by the section cutting out \(3q\).
Thus \(H^0(K)\) maps isomorphically to the tangent plane of \(|\cO_J(3q)|\), and restriction of the original sections to \(J\) is onto.
Gluing along \(J\), base change and the implicit function theorem leave two freely varying levels after imposing the distant equigeneric conditions.

\subsection{The discriminant on the annulus}
Prepare the local equation as a monic cubic in the seam coordinate and remove its quadratic term.
Choose the two levels $u,v'$ as its linear and constant coefficients at $x=y=0$, by analytic extension off $xy=t$ if necessary.
On the central boundary $u=v'=0$ gives the triple cut at $q_0$, with centered coordinate $z$.
On either axis the mixed coefficient of $xz$ (respectively $yz$) is nonzero because one component is transverse to $J$, the other is tangent to it, and they meet transversely.
Removing the quadratic term preserves these coefficients.
Let $c_1,c_2$ be the pure linear coefficients of $x,y$ in the constant term at zero level.

These are independent surface parameters.
On one side put $\eta=p_{A_i}-q_0$ and consider the split member in which the conic passes through $p_{A_i}$.
Its seam cut is $2(q_0+\eta)+(q_0-2\eta)$.
In the plane of seam divisors it differs from the triple cut only in order $\eta^2$, since the three roots in a local trivialization have vanishing first-order sum.
At $q_0$ the transverse branch factor of the split equation has a simple zero in $\eta$.
The conic branch factor has value $O(\eta^2)$ and nonzero normal derivative.
The normal derivative of the split equation thus vanishes simply with $\eta$.
Passing to the triple-cut level changes it by $O(\eta^2)$.
Multiplication by a unit and depressing the cubic do not affect this first derivative except by a nonzero scalar.
This applies independently on the two axes, which are conjugate for real parameters.

Use the scaling
\[
 \begin{gathered}
  t=\epsilon^4,\quad x=\epsilon^2r,\quad y=\epsilon^2/r,\quad z=\epsilon Z,\\
  u=\epsilon^2 U,\quad v'=\epsilon^3 V,\qquad
  (c_1,c_2)=\epsilon(C_1,C_2).
 \end{gathered}
\]
A rotation of $r$ and real changes of scale put the two conjugate mixed coefficients equal to one. Dividing by $\epsilon^3$ gives, locally uniformly with derivatives for $r\ne0$, the limiting equation
\begin{equation}\label{eq:cubic}
    Z^3+UZ+V+(Z+C_1)r+(Z+C_2)/r=0 .
\end{equation}
On the real locus $|r|=1$ and $(C_1,C_2)=(c+id,c-id)$. Clearing $r$ gives a quadratic whose discriminant is
\begin{equation}\label{eq:sextic}
   D(Z)=(Z^3+UZ+V)^2-4((Z+c)^2+d^2).
\end{equation}
When $Z$ is real and $d\ne0$, the leading coefficient of the quadratic is nonzero and a double $r$-root lies on the real circle. Its local double-cover equation has a node at a double discriminant zero and a cusp at a triple zero.

\begin{lemma}\label{sextic}
Put $a=3^{-1/4}$ and $(c,d)=(-a,a/\sqrt3)$.
There is exactly one level $(U,V)$ at which the discriminant \eqref{eq:sextic} has a triple root and another double root, allowing them to coincide in a root of multiplicity at least five.
At that level
\[
 (U,V)=(-3a^2,4a^3),\qquad D(Z)=(Z-a)^3 Z^2(Z+3a).
\]
As $(c,d)$ vary, the incidence imposing the two singularities has a simple real fold there.
\end{lemma}
\begin{proof}
The displayed factorization follows by expansion and $a^4=1/3$.
For uniqueness write $x,y$ for the proposed roots of multiplicities three and two.
Since $[Z^5]D=0$, the sixth root is $-3x-2y$.
Write $P=Z^3+UZ+V$ and determine $U,V$ from the coefficients of $Z^4,Z^3$ in this factorization.
Comparing the remaining coefficients of $Q=P^2-D$ gives
\begin{align*}
 [Z^2]Q&=3(2x+y)^3(2x+3y)/4=4,\\
 [Z]Q&=-3(x+y)^2(2x+y)^3=8c,\\
 Q(0)&=(2x+y)^3(2x^3+6x^2y+6xy^2+y^3)=4(c^2+d^2).
\end{align*}
If $x=0$ the first two equations give $c^4=256/729$, whereas $c^4=1/3$. Otherwise put $T=y/x$. The first two give
\[
 x^4=\frac{16}{3(T+2)^3(3T+2)},\qquad
 c=-\frac{2x(T+1)^2}{3T+2}.
\]
The denominators are nonzero by $[Z^2]Q=4$. Substitution into $c^4=1/3$ and $(c^2+d^2)/c^2=4/3$ gives
\[
 \begin{split}
 (T+2)^3(3T+2)^5-256(T+1)^8&=0,\\
 (T^3+6T^2+6T+2)(3T+2)-4(T+1)^4&=0 .
 \end{split}
\]
Their only common root is zero.
After division of both polynomials by $T$, the second quotient is, up to sign, the monic cubic $T^3-4T^2-6T-2$.
Modulo three it is $T^3+2T^2+1$.
The first quotient has remainder $T^2+T+1$ on division by it modulo three, and the next remainders are $T,1$ up to units.
Monicity of the cubic lifts coprimality to characteristic zero.
Thus $y=0$ and $x=-c=a$.

To examine the fold, both roots are on the same real level
\[
 f(Z)+UZ+V=0,\qquad f(Z)=Z^3-2\sqrt{(Z+c)^2+d^2}.
\]
The double root at $y=0$ is nondegenerate, so its critical coordinate $y=y(U,c,d)$ is smooth.
Impose $V=-f(y)-Uy$.
The equation $f(z)+Uz-f(y)-Uy=0$ now determines $U$ near $z=a$ because its $U$ derivative is $z-y\ne0$.
In the remaining critical equation $f'(z)+U=0$, the root $z=a$ has order exactly two because $f''(a)=0$, $f'''(a)\ne0$, and the first two $z$ derivatives of the eliminated $U$ vanish there.
Its $c$ derivative is $-1/d$, since $f_{Zc}(a)=-2/d$ and $U_c=(f_c(0)-f_c(a))/a=1/d$.
This is the simple fold.
\end{proof}

The same eliminations apply to the actual equation at small $\epsilon>0$.
First take the critical point in the transverse angular coordinate at each root, where its second derivative is nonzero.
Impose the nondegenerate node near $Z=0$ and then the level near $a$.
The nonzero transverse derivative in Lemma~\ref{sextic} persists.
The two real nodal curves appearing at the fold have opposite signs at the changing node because the remaining critical points have opposite second derivatives in the longitudinal direction.
The other node keeps the same real type.

The fold also satisfies Lemma~\ref{rank}.
With $T$ close to zero, take the analytic fourth root $x(T)$ in the proof of Lemma~\ref{sextic}, with $x(0)=a$, and put $y=Tx$.
The three coefficient identities determine $c(T),d(T)$ taking $d(0)>0$.
They yield
\[
 \frac{c^2+d^2}{c^2}
   =\frac{(T^3+6T^2+6T+2)(3T+2)}{3(T+1)^4}.
\]
Its derivative at zero is $2/3$.
Thus the resulting pairs $(c+id,c-id)$ span two complex directions, since their ratio would otherwise be constant.
The simple fold lifts with the remaining boundary variables free, and $t=\epsilon^4$ has zero first derivative.
We can take real Picard-rank-one points on this fold arbitrarily near the rescaled boundary point.

\subsection{All other real branches}
Consider, as in odd genus, a sequence of real rational curves with a singular real branch on such real surfaces approaching the boundary.
Its points in question limit to $J$.
The limiting divisor is real Cartier with nonzero conjugate restrictions and rational image components, all of positive $J$-degree.
A simple seam point again gives a graph.
We first exclude the cut $2p+p'$ at distinct real points.
At the simple point $p'$ the graph in the smoothing contains a full real circle, obtained by following the unique real value of the seam coordinate around $|x|=\sqrt{t}$ with $y=\bar x$.
This real neck exists at $p'$ with the same sign of $t$ as at $p$ because $J(\RR)$ is connected.
The graph circle is embedded in the smooth locus of the real curve.
Its preimage in the real normalization is open and closed.
A real rational curve with a real branch has a smooth normalization with exactly one real circle.
Hence no other real branch could approach $p$.
The seam cut must therefore be $3p$ at a real point.
This reasoning works even for a nonreduced limiting cap restriction.

A triple component on either cap would make $L=3A-D$ divisible by three.
Thus a restriction with just one distinct component is integral, and so is its conjugate.
For two integral restrictions the genus bound of Section~\ref{sec:real} following Lemma~\ref{annulus} excludes a singular branch.
Any remaining splitting has a degree-one component $M$ passing through $p$.
Then $(3M-L)|_J$ is trivial.
By \eqref{eq:kernel}, $3M=L+nD$.
Here $L^2=2s-1$, $LD=s-2$, $D^2=-4(s+1)$, so adjunction gives
\[
   0\le 18p_a(M)=2s+8+2n(s-2)-4(s+1)n^2.
\]
The roots are $1$ and $-(s+4)/(2(s+1))>-2$.
Also $3(M-A)=(n-1)D$, so $n\equiv1\pmod3$.
Thus $n=1$ and the component is the unique curve $A$.
Three degree-one components counted with multiplicities would give $3A=L$, impossible.
The component of degree two left after subtracting \(A\) is the member of the pencil \(|B|\) through $q=A\cap J$, which is unique.
Hence the entire divisor specializes to $C_*$.

At $q$ on either cap there are two transverse branches, of projection degrees one and two and local $\delta_i=1$.
Formula~\eqref{eq:annulus} now gives $2\delta_{\rm ann}+R_{\rm ann}=6$.
The defect away from the seam is at most $g-2$, while a singular branch gives $R_{\rm ann}\ge1$.
Consequently $\delta_{\rm ann}=2$ and all the distant contact multiplicities persist equigenerically.
This puts the level in the two-parameter family studied above.
The singular real branch is either an ordinary cusp with one more real singularity of $\delta=1$, or a single unibranch singularity of $\delta=2$.
Indeed another branch through a singular branch would add at least two merely by their intersection, and singularities off the real locus come in pairs.

To apply Lemma~\ref{sextic} to every such branch, we must bound its rescaled coordinates.
At a real singular branch $r=e^{i\theta}$ is already bounded above and below.
In the depressed cubic the coefficient of $z$ is $u+x A_1+y A_2$, where $A_1,A_2$ tend to the normalized mixed coefficients one.
The constant term is
\[
 v'+x\{c_1+O(|x|+|y|+|u|+|v'|+|t|)\}
    +y\{c_2+O(|x|+|y|+|u|+|v'|+|t|)\},
\]
with bounded analytic coefficients. If $|z|/\epsilon\to\infty$, the level equation and its $z$ derivative imply
\[
 |u|=O(|z|^2+\epsilon^2),\qquad
 |v'|=O(|z|^3+\epsilon^2|z|+\epsilon^3).
\]
Write \(F\) for the local level equation at this point. Its angular derivative is \(-2\epsilon^2z\sin\theta+o(\epsilon^2|z|)\), so \(\sin\theta=o(1)\). The Hessian entries satisfy
\[
 |F_{\theta\theta}|\sim2\epsilon^2|z|,\qquad
 F_{zz}=6z,\qquad F_{z\theta}=O(\epsilon^2).
\]
If \(|z|/\epsilon\to\infty\), then \(|F_{zz}F_{\theta\theta}|\) dominates \(|F_{z\theta}|^2\) and the Hessian is nonsingular.
An ordinary node has immersed branches, a contradiction.
Thus $z=O(\epsilon)$, $u=O(\epsilon^2)$, $v'=O(\epsilon^3)$.
The $z$-derivative equation bounds $Z$ at any second real singularity on this level as well.

At a limiting real singularity the transverse second derivative in $r$ is nonzero since $d\ne0$.
Local Weierstrass preparation gives a double cover also for the nearby rescaled equations.
A cusp and a second singularity of $\delta=1$ require discriminant zeros of orders at least three and two.
Coalescence gives order at least five.
A single unibranch singularity of $\delta=2$ also gives order five.

At a fixed real $Z$ the limiting quadratic has only one possible repeated $r$-root, so if the $Z$ values coalesce the two singularities are indeed in one such neighborhood.
Conservation of multiplicity and Lemma~\ref{sextic} give the unique limiting level and the two distinct points $a,0$.
The local eliminations there allow exactly the cusp and the nondegenerate node already found.
Thus every other real rational member on the nearby chosen fold has only immersed real branches.

The distinguished curve is integral at the Picard-rank-one point and its local defects sum to $g$.
Any nearby rational member specializing to it must retain the defect in every chosen neighborhood by upper semicontinuity.
At the distant contacts the equigeneric loci consist of squares and have only smooth branches.
Real signs there are constant (the two caps are conjugate).
At $a,0$ the complete local incidence is the pair of sheets in the simple fold.
Lemma~\ref{parity} gives Theorem~\ref{odd} also in even genus.

\begin{samepage}
\begin{proof}[Proof of Theorem~\ref{main}]
For \(g=2\) the assertion is \cite[Thm.~1.2]{zhan}.
Suppose \(g\ge3\).
By Theorem~\ref{two-positions} the action on an enumerative fiber satisfies the hypotheses of Proposition~\ref{group-large}, so \(\Alt_{N_g}\subseteq G_g\).
The real loop of Theorem~\ref{odd} has negative sign.
Since the alternating group has index two, \(G_g=\Sym_{N_g}\).
\end{proof}
\end{samepage}

\end{document}